\documentclass[11pt,table]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amscd,amsmath,amsxtra,amsthm,amssymb,xr,mathrsfs,mathtools,enumerate,comment,orcidlink}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usetikzlibrary{calc}
\usepackage{tikz-3dplot}
\IfFileExists{stmaryrd.sty}{\usepackage{stmaryrd}}{}
\IfFileExists{commath.sty}{\usepackage{commath}}{}
\usepackage{multirow}
\usepackage{xcolor}
\usepackage{graphics}
\usepackage{longtable}
\usepackage{pdflscape}
\usepackage{booktabs}
\usepackage{hyperref}

\definecolor{vegasgold}{rgb}{0.77, 0.7, 0.35}
\definecolor{darkgoldenrod}{rgb}{0.72, 0.53, 0.04}
\definecolor{gold(metallic)}{rgb}{0.83, 0.69, 0.22}

\hypersetup{
 colorlinks=true,
 linkcolor=darkgoldenrod,
 filecolor=brown,
 urlcolor=gold(metallic),
 citecolor=darkgoldenrod,
}

\usepackage[all,cmtip]{xy}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{mcy}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sh}{\mathord}{mcy}{"58}

\usepackage[T1]{fontenc}
\usepackage{lmodern}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{theorem*}{Theorem}
\newtheorem*{ass*}{Assumption}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\op}[1]{\operatorname{#1}}

\newcommand{\bP}{\mathbb{P}}

\newcommand{\bA}{\mathbf{A}}

\newcommand{\Gal}{\op{Gal}}

\newcommand{\ord}{\mathrm{ord}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathbb{F}}

\newcommand{\cO}{\mathcal{O}}

\renewcommand{\div}{\mathrm{div}}

\DeclareMathSymbol{\sha}{\mathord}{mcy}{"58}

\makeatletter
\newcommand{\mylabel}[2]{#2\def\@currentlabel{#2}\label{#1}}
\makeatother

\numberwithin{equation}{section}

\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}

\newcommand{\Frob}{\operatorname{Frob}}

\newcommand{\Ore}{K\{\tau\}}
\newcommand{\cent}{\mathcal Z}
\newcommand{\qdeg}{\deg_{\tau}}
\newcommand{\ol}{\overline}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\lc}{\operatorname{lc}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}

\allowdisplaybreaks[2]

\hypersetup{pdftitle={Rational torsion of Drinfeld modules over finite fields},
  pdfsubject={Rational torsion, endomorphism rings and isomorphism classes}}

\title[Rational torsion of Drinfeld modules]
{Rational torsion of Drinfeld modules\\over finite fields}

\author[A.~Ray]{Anwesh Ray}
\address[Ray]{Chennai Mathematical Institute, H1, SIPCOT IT Park, Kelambakkam, Siruseri, Tamil Nadu 603103, India}
\email{anwesh@cmi.ac.in}



\begin{document}

\begin{abstract}
Bastioni, Darwish and Micheli used rational torsion on Drinfeld
modules to construct locally recoverable rank-metric codes.
In this context, Armana, Berardini, Caruso, Leudi\`ere, Nardi
and Pazuki asked under what conditions one can find a split
polynomial $h$ for which the $h$-torsion is rational.

In this article we prescribe $h$ and allow the Drinfeld module
to vary. Let $h\in\F_q[T]$ be monic and squarefree of degree
$s\geq1$ and let $r\geq3$. We study the least $m$ for which
there exists a Drinfeld module of rank $r$ over $\F_{q^m}$
with rational $h$-torsion and characteristic of degree $m$.
For $q$ sufficiently large in terms of $r$ and $s$ we
determine when the lower bound $m\geq rs$ is attained for
every such $h$. For $m=rs+2$ we also obtain an asymptotic
formula for the number of isomorphism classes of such modules.
Our results give criteria for attaining the smallest possible
alphabet in the above construction and provide families of
locally recoverable rank-metric codes with prescribed parameters.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $k=\F_q$ be a finite field of characteristic $p$ and set
$A:=k[T]$. Fix a monic squarefree polynomial $h\in A$ of degree
$s\geq1$ and an integer $r\geq3$. Given a Drinfeld $A$-module
$\phi$ of rank $r$ over $K=\F_{q^m}$, denote by $\phi[h]$ the
group of its $h$-torsion points in an algebraic closure $\ol k$
of $k$. In this article we are interested in how small one can
take $m$ so that there exists a Drinfeld module $\phi$ for which
all points in $\phi[h]$ are rational over $K$. Thus we keep $r$
and $h$ fixed and allow $\phi$ to vary.

This question was raised in a related form by Armana, Berardini,
Caruso, Leudi\`ere, Nardi and Pazuki
\cite[following Theorem~6.16]{survey}. Our interest in this
question stems from its applications to the construction of
error-correcting codes. When all the roots of $h$ lie in
$k^\times$, Bastioni, Darwish and Micheli
\cite[Theorems~3.1 and~3.3]{BDM} use the rational $h$-torsion
of Drinfeld modules to construct optimal rank-metric codes of
length $rs$ over $K$. The $rs$ symbols of a codeword are divided
into $s$ groups of size $r$. An erased symbol can be recovered
from the other symbols in its group, cf.\ \cite[Section~5.1]{BDM}.
Thus for fixed $r$ and $h$, minimizing $m$ amounts to minimizing
the size $q^m$ of the alphabet in this construction.

In order to make the question precise, recall that $\phi$ is
determined by the action of $T$ on $\ol k$ given by
\[
 \phi_T(w)=\theta w+g_1w^q+\cdots+g_rw^{q^r}
\]
where the coefficients belong to $K$ and $g_r\ne0$. The
characteristic of $\phi$ is the ideal generated by the minimal
polynomial of $\theta$ over $k$. Its degree is $[k(\theta):k]$. Writing $h=\sum_{i=0}^s h_iT^i$ we have
$\phi_h(w)=\sum_{i=0}^s h_i\phi_T^{\circ i}(w)$ where
$\phi_T^{\circ i}$ denotes the $i$-fold iterate of $\phi_T$
and $\phi_T^{\circ 0}(w)=w$. Thus $\phi_h(w)$ has degree
$q^{rs}$ and derivative $h(\theta)$. Throughout we require
that $h(\theta)\ne0$. Thus $\phi[h]$ consists of the $q^{rs}$
distinct roots of $\phi_h(w)$. In particular $\phi[h]\subseteq K$
implies that $m\geq rs$.

For a given Drinfeld module $\phi$ over $K$, Leudi\`ere and
Scheidler \cite[Proposition~5.2]{LS} determine the polynomials
$h$ prime to the characteristic for which $\phi[h]\subseteq K$.
Here $h$ is prescribed and need not split over $k$. We say that
$m$ is \emph{admissible} if there exists a Drinfeld $A$-module
$\phi$ of rank $r$ over $K$ such that $h(\theta)\ne0$,
$k(\theta)=K$ and $\phi[h]\subseteq K$. Denote the least such
$m$ by $\mu_r(h)$ and set $\mu_r(h)=\infty$ if no such $m$ exists.

\medskip
\noindent\textbf{Question.} \emph{With respect to notation above, under what conditions is 
$\mu_r(h)=rs$? What if we restrict ourselves to those $h$
which split over $k$?}
\medskip

The following result shows in particular that if $p\nmid s$ or $s=p$ and $h$ is split, then $\mu_r(h)=rs$.

\begin{theorem}\label{thm:uniform}
Let $r\geq3$ and $s\geq1$. Suppose that $q$ is sufficiently
large in terms of $r$ and $s$. Set $Q:=q^r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $\mu_r(h)=rs$ for every split squarefree $h$ of
degree $s$ if and only if $p\nmid s$ or $s=p$.
\item We have $\mu_r(h)=rs$ for every squarefree $h$ of degree $s$
if and only if one of the following conditions holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $p\nmid s$ and $Q\equiv1\bmod\ell$ for every prime
$\ell\mid s$. If $4\mid s$ we require in addition that $Q\equiv1\bmod4$.
\item We have $s=p$ and $p-1\mid r$.
\end{enumerate}
\end{enumerate}
\end{theorem}

We next count the isomorphism classes of Drinfeld modules over $K$ of rank $r$ when $m=rs+2$.
To explain this choice of $m$ set $\tau(w):=w^q$ and $Y:=\phi_T$.
Denote by $\Ore$ the ring of polynomials in $\tau$ over $K$ with
multiplication given by composition. By Lemma~\ref{lem:division}
we have $\phi[h]\subseteq K$ if and only if there exists
$X\in\Ore$ such that
\[
 Xh(Y)=\tau^m-1.
\]
Moreover $XY=YX$ and $\qdeg X=m-rs$. Thus $X$ is a scalar
when $m=rs$. When $m=rs+2$ the degree of $X$ in $\tau$ is
two. This allows us to count the classes by means of double
covers of the projective line.

Set $m:=rs+2$ and $K:=\F_{q^m}$. Denote by $\mathcal D_r(K)$
the set of $K$-isomorphism classes of Drinfeld $A$-modules
of rank $r$ over $K$. Here we allow the $A$-field structure
on $K$ to vary. For each such module $\phi$ denote by
$\theta_\phi$ the constant coefficient of $\phi_T\in\Ore$.
Consider the following subsets of $\mathcal D_r(K)$
\[
 \begin{aligned}
 \mathcal M^*(h)&:=\{[\phi]\in\mathcal D_r(K)\mid
 h(\theta_\phi)\ne0\text{ and }\phi[h]\subseteq K\}\\
 \mathcal M(h)&:=\{[\phi]\in\mathcal M^*(h)\mid
 k(\theta_\phi)=K\}.
 \end{aligned}
\]
Set $M^*(h):=\#\mathcal M^*(h)$ and $M(h):=\#\mathcal M(h)$.
Thus in defining $M(h)$ we require that the characteristic of
$\phi$ have degree $m$ whereas in defining $M^*(h)$ we allow
its degree to be any divisor of $m$. All implied constants
depend at most on $r$ and $s$.

\begin{theorem}\label{thm:count}
The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $M(h)=q^{2r+1}+O(q^{2r+1/2})$. The same estimate
holds on imposing \eqref{eq:restrictions}.
\item We have $M^*(h)=q^B+O(q^{B-1/2})$ where
\[
 B=\begin{cases}
 2r+1&\text{if $r$ is odd or $s\leq3$}\\
 r(s+1)/2&\text{if $r$ is even and $s\geq4$}.
 \end{cases}
\]
In the second case the same estimate holds on requiring
$[k(\theta):k]=m/2$.
\end{enumerate}
\end{theorem}

\noindent It follows from Propositions~\ref{prop:centralizer} and
\ref{prop:inverse} that all but $O(q^{2r})$ of the classes
in $\mathcal M(h)$ satisfy
\begin{equation}\label{eq:restrictions}
 \End_K(\phi)\cap K=k
 \quad\text{and}\quad
 \{U\in\End_K(\phi)\mid\qdeg U=1\}=\varnothing.
\end{equation}
In particular, imposing these additional conditions does
not affect the asymptotic estimate in
Theorem~\ref{thm:count}\textup{(i)}.

In Section~\ref{sec:prelim} we recall some basic facts about
Drinfeld modules. In Section~\ref{sec:codes} we explain how
our results apply to the construction of locally recoverable
rank-metric codes due to Bastioni, Darwish and Micheli
\cite{BDM}. In Section~\ref{sec:small} we show that
$\mu_r(h)=rs$ if and only if there exists $b\in\F_{q^r}^\times$
of degree $r$ over $k$ such that $h(T)-b$ is irreducible over
$\F_{q^r}$. To prove Theorem~\ref{thm:uniform} we study the
Galois group of $h(T)-U$ over $k(U)$ and apply the Chebotarev
density theorem in the form given by Entin
\cite[Theorem~3]{Entin}.

The last two sections are devoted to the proof of
Theorem~\ref{thm:count}. Recall that $m=rs+2$ and that
$X$ and $Y$ commute with $\qdeg X=2$. If $Y\notin k[X]$
we show that $Y$ satisfies an irreducible quadratic equation
$Y^2+\lambda(X)Y=f(X)$ over $k(X)$ with $\lambda$ and $f$
in $k[T]$. We are thus led to consider double covers of
$\bP^1$ with affine equation
\[
 y^2+\lambda(x)y=f(x).
\]
In Section~\ref{sec:curve} we use Drinfeld's construction
of rank one modules from divisor classes, as described by
Thakur \cite[\S\S 0.3.4--0.3.5]{Thakur}, to associate
Drinfeld modules of rank $r$ to such curves. For a similar
construction over elliptic curves see Green and Papanikolas
\cite{GP}. Applying a result of Entin \cite[Theorem~1]{Entin}
we obtain $q^{2r+1}+O(q^{2r+1/2})$ distinct classes in
$\mathcal M(h)$.

In Section~\ref{sec:inverse} we recover the equation of the
curve from the Drinfeld module and show that all but
$O(q^{2r})$ of the classes in $\mathcal M^*(h)$ for which
$Y\notin k[X]$ arise from the above construction. It remains
to consider the case when $Y=a(X)$ for some $a\in k[T]$.
In this case $r=2\deg a$ and $[k(\theta):k]\leq m/2$.
Thus none of these classes belong to $\mathcal M(h)$.
We reduce their count to that of supersingular Drinfeld
modules of rank two and use the formula in
\cite[Corollary~4.4.12]{Papikian} to show that their number is
\[q^{r(s+1)/2}+O(q^{r(s+1)/2-1/2}).\] These classes account
for the larger main term in the estimate for $M^*(h)$
when $r$ is even and $s\geq4$.


\section{Preliminaries on Drinfeld modules}\label{sec:prelim}

As before $k=\F_q$ and $A=k[T]$. In this section we let $r$
be any positive integer. We recall some basic facts about
Drinfeld modules, cf.\ \cite[Chapters~3 and~4]{Papikian}
and \cite[Section~2.1]{BDM}.

Let $L$ be an extension of $k$ and denote by $\ol L$ an algebraic
closure of $L$. A polynomial $f\in L[w]$ is said to be
\emph{$k$-linear} if $f(w+z)=f(w)+f(z)$ and $f(cw)=cf(w)$
as polynomial identities for all $c\in k$. By
\cite[Lemma~3.1.4]{Papikian} these are precisely the polynomials
of the form $f(w)=\sum_{i=0}^v b_iw^{q^i}$ with $b_i\in L$.
Denote by $L\langle w\rangle$ the ring of $k$-linear polynomials
with respect to addition and composition. Its identity is $w$
and we identify $b\in L$ with $bw$.

Let $\tau$ denote the $q$-power Frobenius on $\ol L$. Since
$(bw)^q=b^qw^q$ we have $\tau b=b^q\tau$ for all $b\in L$.
Set $L\{\tau\}:=\bigoplus_{i\geq0}L\tau^i$ with multiplication
given by $(a\tau^i)(b\tau^j)=ab^{q^i}\tau^{i+j}$. We have an
isomorphism of $k$-algebras $L\langle w\rangle\xrightarrow{\sim}L\{\tau\}$ given by mapping $\sum_{i=0}^v b_iw^{q^i}$ to $\sum_{i=0}^v b_i\tau^i$. For $U\in L\{\tau\}$ denote by $U(w)$ the corresponding
$k$-linear polynomial. Thus $(UV)(w)=U(V(w))$.

Let $U=\sum_{i=u}^v b_i\tau^i$ with $b_ub_v\ne0$. We call
$u$ the \emph{height} of $U$ and set
$\operatorname{ht}_\tau(U):=u$ and $\qdeg U:=v$. Denote by
$\lc(U):=b_v$ the leading coefficient of $U$. For
$0\ne V\in L\{\tau\}$ we have
\[
 \begin{aligned}
 \qdeg(UV)&=\qdeg U+\qdeg V\\
 \operatorname{ht}_\tau(UV)&=\operatorname{ht}_\tau(U)
                              +\operatorname{ht}_\tau(V)\\
 \lc(UV)&=\lc(U)\lc(V)^{q^v}.
 \end{aligned}
\]

Denote by $\partial\colon L\{\tau\}\to L$ the homomorphism of
$k$-algebras taking $U$ to its constant coefficient. Since the
derivative of $w^{q^i}$ is zero for $i>0$ we have
$U'(w)=\partial(U)$. Writing $U=U_0\tau^u$ we see that
$U_0(w)$ has degree $q^{v-u}$ and derivative $b_u\ne0$.
Thus $U_0(w)$ has $q^{v-u}$ distinct roots in $\ol L$.
Since $w\mapsto w^{q^u}$ is a bijection on $\ol L$ the same
holds for $U(w)$. Its roots form a $k$-vector space and hence
\begin{equation}\label{eq:qroots}
 \dim_k\ker U=\qdeg U-\operatorname{ht}_\tau(U).
\end{equation}

An \emph{$A$-field} is a field $L$ equipped with a homomorphism
of $k$-algebras $\gamma\colon A\to L$. The ideal $\ker\gamma$
is the \emph{$A$-characteristic} of $L$. Since $A=k[T]$ the
choice of $\gamma$ amounts to that of $\theta:=\gamma(T)\in L$.
In particular $\gamma(a)=a(\theta)$ for all $a\in A$. When
$L=K=\F_{q^m}$ let $P$ be the minimal polynomial of $\theta$
over $k$ and set $d:=\deg P$. Then $\ker\gamma=(P)$ and
$\gamma$ induces an isomorphism
\[
 A/(P)\xrightarrow{\sim}k(\theta)=\F_{q^d}.
\]
Thus $d\mid m$. The condition $k(\theta)=K$ in the definition of
$\mu_r(h)$ amounts to requiring $d=m$. In the count $M^*(h)$
we allow $k(\theta)$ to be a proper subfield of $K$.

\begin{definition}[{\cite[Definition~3.2.2]{Papikian}}]
A \emph{Drinfeld $A$-module} of rank $r$ over $L$ is a
homomorphism of $k$-algebras $\phi\colon A\to L\{\tau\}$
taking $a$ to $\phi_a$ such that $\partial(\phi_a)=\gamma(a)$ and $\qdeg\phi_a=r\deg a$ for every $0\ne a\in A$.
\end{definition}

It suffices to specify
\[
 Y:=\phi_T=\theta+g_1\tau+\cdots+g_r\tau^r
\]
with $g_i\in L$ and $g_r\ne0$. Indeed, for
$a=\sum_{j=0}^v a_jT^j$ with $a_v\ne0$ we have
\[
 \phi_a=a(Y)=\sum_{j=0}^v a_jY^j.
\]
The constant coefficient of $\phi_a$ is $a(\theta)$ and its
leading term is
$a_v\big(\prod_{j=0}^{v-1}g_r^{q^{rj}}\big)\tau^{rv}$.
In particular $\phi$ identifies $A$ with $k[Y]$. For an
extension $E/L$ denote by $\phi(E)$ the additive group of $E$
endowed with the $A$-module structure $a\cdot w:=\phi_a(w)$.

A \emph{morphism} from $\phi$ to $\psi$ over $L$ is an element
$U\in L\{\tau\}$ such that $U\phi_a=\psi_aU$ for all $a\in A$,
cf.\ \cite[Definition~3.3.1]{Papikian}. It suffices to check
this relation for $a=T$. In particular the endomorphism ring
of $\phi$ over $L$ is the centralizer of $Y$ given by
\[
 \End_L(\phi)=\cent(Y):=\{U\in L\{\tau\}\mid UY=YU\}.
\]
Since the units of $L\{\tau\}$ are the nonzero scalars,
$\phi$ and $\psi$ are isomorphic over $L$ if and only if
for some $c\in L^\times$ we have
\[
 \psi_T=c^{-1}Yc=\theta+\sum_{i=1}^r g_ic^{q^i-1}\tau^i.
\]
We call the orbit of $Y$ under this action its \emph{scalar
class}. Thus isomorphic modules have the same $\theta$.
Moreover $c\in L$ belongs to $\End_L(\phi)$ if and only if
$c^{q^i}=c$ for every $i$ such that $g_i\ne0$.

For $0\ne a\in A$ the polynomial $\phi_a(w)$ is called the
\emph{$a$-division polynomial} of $\phi$. Its roots form the
group of \emph{$a$-torsion points}
\[
 \phi[a]:=\{w\in\ol L\mid\phi_a(w)=0\}.
\]
Since $\phi_a\phi_b=\phi_b\phi_a$ for all $b\in A$ the group
$\phi[a]$ is an $A$-submodule of $\phi(\ol L)$ annihilated
by $a$. The splitting field $L(\phi[a])$ is called the
\emph{$a$-division field}. We say that the $a$-torsion is
rational over $L$ if $\phi[a]\subseteq L$. If $a(\theta)\ne0$
then $\operatorname{ht}_\tau(\phi_a)=0$ and hence
$\dim_k\phi[a]=r\deg a$ by \eqref{eq:qroots}.

For relatively prime nonzero elements $a$ and $b$ of $A$ we have
\[
 \phi[ab]=\phi[a]\oplus\phi[b].
\]
Indeed, choose $u$ and $v$ in $A$ such that $ua+vb=1$.
For $w\in\phi[ab]$ we have
$w=\phi_{vb}(w)+\phi_{ua}(w)$ where the two summands belong to
$\phi[a]$ and $\phi[b]$ respectively. Both summands vanish if
$w$ belongs to the intersection. The reverse inclusion follows
from $\phi_{ab}=\phi_a\phi_b=\phi_b\phi_a$, cf.\
\cite[Lemma~3.5.1]{Papikian}.

Let $h$ be as in the introduction and suppose that $h(\theta)\ne0$.
Denote by $\mathcal P(h)$ the set of monic irreducible factors
of $h$. For each $\lambda\in\mathcal P(h)$ set
$k_\lambda:=A/(\lambda)$ and $W_\lambda:=\phi[\lambda]$.
The action of $A$ on $W_\lambda$ factors through $k_\lambda$.
Since $\dim_k W_\lambda=r\deg\lambda$ we have
\[
 \phi[h]=\bigoplus_{\lambda\in\mathcal P(h)}W_\lambda\]
 and $\dim_{k_\lambda}W_\lambda=r$. It follows from the Chinese remainder theorem that
$\phi[h]\simeq(A/(h))^r$ as $A$-modules. In particular, if
$h$ splits over $k$ then for each root $a$ of $h$ the space
\[
 \phi[T-a]=\{w\in\ol L\mid\phi_T(w)=aw\}
\]
is an eigenspace of dimension $r$ over $k$.

Suppose now that $L=K$ and let $P$ and $d$ be as above.
We record what happens to the torsion when $P\mid a$. Set
$i:=\operatorname{ht}_\tau(\phi_P)$. Since $P(\theta)=0$ we
have $1\leq i\leq rd$. Let $b$ be the coefficient of $\tau^i$
in $\phi_P$. Comparing the coefficients of $\tau^i$ in
$Y\phi_P=\phi_PY$ gives $\theta b=b\theta^{q^i}$. Since $b\ne0$ and $k(\theta)=\F_{q^d}$ we have $d\mid i$.
The integer $H(\phi):=i/d$ is called the \emph{height} of
$\phi$. Thus $1\leq H(\phi)\leq r$. Writing $a=P^ju$ with
$P\nmid u$ we have $\phi_a=\phi_P^j\phi_u$ and
$\operatorname{ht}_\tau(\phi_u)=0$. By \eqref{eq:qroots}
we obtain $\operatorname{ht}_\tau(\phi_a)=jdH(\phi)$ and \[\dim_k\phi[a]=r\deg a-jdH(\phi).
\]
We say that $\phi$ is \emph{supersingular} if $H(\phi)=r$,
cf.\ \cite[Definition~4.1.9 and Theorem~4.4.1]{Papikian}.
Since $\qdeg\phi_P=rd$ we have $H(\phi)=r$ if and only if
 \[\phi_P=\mu\tau^{rd}\] for some $\mu\in K^\times$, if and only if $\phi[P]=\{0\}$. We use this criterion in rank two in Section~\ref{sec:free}.

We now return to the case $h(\theta)\ne0$. Let
$G_K:=\Gal(\ol k/K)$ and set $W:=\phi[h]$. Since the
coefficients of $\phi_a$ belong to $K$ for all $a\in A$ we have
\[
 \sigma(\phi_a(w))=\phi_a(\sigma(w))
\]
for $\sigma\in G_K$ and $w\in\ol k$. Thus $G_K$ acts on $W$
by $A$-module automorphisms and preserves each $W_\lambda$.
We obtain the Galois representation
\[
 \rho_h\colon G_K\longrightarrow\Aut_{A/(h)}(W)
 \simeq\prod_{\lambda\in\mathcal P(h)}
 \Aut_{k_\lambda}(W_\lambda).
\]
The fixed field of $\ker\rho_h$ is $K(\phi[h])$. Since the
restriction of $\tau^m$ generates the Galois group of this
extension we have
\[
 [K(\phi[h]):K]=\ord(\tau^m|_W)\]
and $W\subseteq K$ if and only if $(\tau^m-1)|_W=0$ by \cite[Theorem~1.6.2]{Papikian}. We express the latter
condition as a divisibility relation in $\Ore$.

\begin{lemma}\label{lem:division}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ over $K$ and
let $h\in A$ have degree $s\geq1$ with $h(\theta)\ne0$.
Then $\phi[h]\subseteq K$ if and only if there exists
$X\in\Ore$ such that
\begin{equation}\label{eq:division}
 Xh(Y)=\tau^m-1.
\end{equation}
Such an $X$ is unique and satisfies
\[
 \qdeg X=m-rs\quad\text{and}\quad
 XU=UX\quad\text{for all }U\in\cent(Y).
\]
\end{lemma}

\begin{proof}
Suppose that $\phi[h]\subseteq K$. By the division algorithm
\cite[Theorem~3.1.13]{Papikian} we may write
\[
 \tau^m-1=Xh(Y)+R
\]
where $R=0$ or $\qdeg R<rs$. For $w\in\phi[h]$ we have
$R(w)=w^{q^m}-w-X(\phi_h(w))=0$. If $R\ne0$ then
\eqref{eq:qroots} gives
\[
 rs=\dim_k\phi[h]\leq\dim_k\ker R\leq\qdeg R<rs
\]
which is a contradiction. Conversely \eqref{eq:division} implies
that $\phi[h]\subseteq\ker(\tau^m-1)=K$.

The uniqueness of $X$ and the formula for $\qdeg X$ follow
from the additivity of the degree under multiplication.
Since $c^{q^m}=c$ for every $c\in K$ the element $\tau^m$
lies in the centre of $\Ore$. Thus for $U\in\cent(Y)$ we have
\[
 UXh(Y)=U(\tau^m-1)=(\tau^m-1)U=XUh(Y).
\]
Cancelling $h(Y)$ gives $UX=XU$.
\end{proof}

Taking constant coefficients in \eqref{eq:division} gives
$\partial(X)h(\theta)=-1$. In particular if $m=rs$ then
$X=-h(\theta)^{-1}$ and
\[
 h(Y)=h(\theta)(1-\tau^m).
\]
For instance let $h=T-a$ with $a\in k$ and take $m=r$.
Choose $\theta$ generating $K$ over $k$ with $\theta\ne a$.
Then $\phi_T=\theta+(a-\theta)\tau^r$ gives
$\phi_{T-a}(w)=(\theta-a)(w-w^{q^r})$ and hence
$\phi[T-a]=K$.

More generally, let $e\mid m$ and set $k_0:=\F_{q^e}$.
For $u\in K^\times$ the relation $\tau^e u=u^{q^e}\tau^e$
gives
\[
 (u\tau^e)^{m/e}
 =\left(\prod_{j=0}^{m/e-1}u^{q^{ej}}\right)\tau^m
 =\Nm_{K/k_0}(u)\tau^m.
\]
Since $K^\times$ is cyclic the norm
$u\mapsto u^{(q^m-1)/(q^e-1)}$ maps $K^\times$ onto
$k_0^\times$. In the next section we use this identity with
$e=r$ to prescribe the leading coefficient of $h(Y)$.

\section{Rank-metric codes and rational torsion}\label{sec:codes}

In this section we explain how the question considered in the
introduction arises in the construction of error-correcting codes.
We first recall some basic notions from coding theory.
Following \cite[Section~3]{BDM} and \cite[Section~6]{survey}
we then explain how the rational $h$-torsion of a Drinfeld
module of rank $r$ gives rise to a locally recoverable
rank-metric code of length $rs$ over $\F_{q^m}$ when $h$ has
$s$ distinct roots in $k^\times$. For fixed $q$, $r$ and $h$
our interest in minimizing $m$ stems from the desire to keep
the size of the alphabet as small as possible.

Let $k=\F_q$ and $K=\F_{q^m}$. A \emph{linear code} of
length $n$ and dimension $\ell$ over $K$ is a $K$-linear
subspace $C$ of $K^n$ of dimension $\ell$. The elements of
$C$ are called \emph{codewords} and $K$ is called the
\emph{alphabet} of $C$. For $c\in K^n$ its Hamming weight
and rank weight are given by
\[
 \op{wt}_H(c):=\#\{j\mid c_j\ne0\}
 \quad\text{and}\quad
 \op{wt}_{\rm rk}(c):=\dim_k\left(\sum_{j=1}^n kc_j\right)
\]
respectively. The distance between two words is the weight
of their difference. Fixing a basis of $K$ over $k$ we may
identify $c$ with the matrix $M_c\in k^{m\times n}$ whose
$j$th column consists of the coordinates of $c_j$ in this
basis. Then
\[
 \op{wt}_{\rm rk}(c)=\operatorname{rank}_k M_c\leq\op{wt}_H(c).
\]
A linear code endowed with the rank distance is called a
\emph{rank-metric code}.

Suppose that a codeword $c$ is transmitted and that the
received word is $c+e$. The rank weight of $e$ is the least
integer $z$ for which there exist $\epsilon_\nu\in K$ such
that
\[
 e_j=\sum_{\nu=1}^z b_{\nu j}\epsilon_\nu
 \quad\text{with }b_{\nu j}\in k.
\]
Thus an error of rank one may affect every coordinate of
$c$. Such errors arise naturally in linear network coding,
cf.\ \cite[Section~III]{SKK}. Setting
\[
 d_{\rm rk}(C):=\min_{0\ne c\in C}\op{wt}_{\rm rk}(c)
\]
we see from the triangle inequality that every error of
rank at most $z$ can be corrected if $2z<d_{\rm rk}(C)$.

Suppose that $n\leq m$. Since deleting $d_{\rm rk}(C)-1$
coordinates is injective on $C$ we obtain the Singleton bound
\[
 d_{\rm rk}(C)\leq n-\ell+1.
\]
A code attaining this bound is called a \emph{maximum rank
distance code}. The Gabidulin codes \cite{Gabidulin} are
examples of such codes. Indeed, let $w_1,\ldots,w_n\in K$
be linearly independent over $k$ and set
\[
 G_\ell:=\left\{(f(w_j))_{j=1}^n\ \middle|\
 f(w)=\sum_{i=0}^{\ell-1}c_iw^{q^i}
 \text{ with }c_i\in K\right\}.
\]
Since a nonzero polynomial of the above form has at most
$q^{\ell-1}$ roots, its kernel has dimension at most
$\ell-1$ over $k$. Thus $\dim_K G_\ell=\ell$ and
$d_{\rm rk}(G_\ell)=n-\ell+1$.

We now explain the relevance of rational torsion to the
construction of locally recoverable codes, following
\cite[Section~3]{BDM} and \cite[Theorem~6.16]{survey}.
Let $\phi$ be a Drinfeld module of rank $r$ over $K$ and set
\[
 h(T):=\prod_{\nu=1}^s(T-a_\nu)
\]
where the $a_\nu$ are distinct elements of $k^\times$.
Suppose that $h(\theta)\ne0$ and $\phi[h]\subseteq K$.
We have
\[
 \phi[h]=\bigoplus_{\nu=1}^s W_\nu
 \quad\text{where}\quad
 W_\nu:=\phi[T-a_\nu].
\]
Each $W_\nu$ has dimension $r$ over $k$ and
$\phi_T(w)=a_\nu w$ for $w\in W_\nu$.

Fix integers $1\leq t<r$ and $1\leq L\leq s$. Choose a
$k$-basis of each $W_\nu$ and denote by $\mathcal B$ the
union of these bases. Consider the space of polynomials
\[
 \mathcal V:=\left\{
 \sum_{i=0}^{L-1}\sum_{j=0}^{t-1}
 c_{ij}\phi_{T^i}(w)^{q^j}
 \ \middle|\ c_{ij}\in K\right\}
\]
and the associated evaluation code
\[
 C_\phi:=\{(f(w))_{w\in\mathcal B}\mid f\in\mathcal V\}.
\]
The polynomials $\phi_{T^i}(w)^{q^j}$ have distinct degrees
$q^{ri+j}$. Since every nonzero $f\in\mathcal V$ has degree
at most $q^{r(L-1)+t-1}$ we obtain
\[
 \dim_K C_\phi=Lt
 \quad\text{and}\quad
 d_{\rm rk}(C_\phi)\geq rs-r(L-1)-t+1.
\]

For $w\in W_\nu$ we have $\phi_{T^i}(w)=a_\nu^iw$ and hence
\[
 f(w)=\sum_{j=0}^{t-1}
 \left(\sum_{i=0}^{L-1}c_{ij}a_\nu^i\right)w^{q^j}.
\]
Thus the restriction of $C_\phi$ to each group of $r$
coordinates is a Gabidulin code of dimension $t$.
In particular, any $t$ symbols in a group determine all
the remaining symbols in that group. This property is
referred to as \emph{rank-locality}.

Finally, requiring a codeword to vanish on $L-1$ groups
and on $t-1$ coordinates of another group imposes at most
$(L-1)t+t-1=Lt-1$ independent linear conditions. Thus there
exists a nonzero codeword satisfying these conditions and
we obtain
\[
 d_{\rm rk}(C_\phi)=rs-r(L-1)-t+1.
\]
In particular the code attains the Singleton bound for
codes with the prescribed rank-locality.

The length of $C_\phi$ is $rs$ whereas the size of its
alphabet is $q^m$. Since $\dim_k\phi[h]=rs$ we necessarily
have $m\geq rs$. Theorem~\ref{thm:uniform} determines when
this lower bound can be attained for every split squarefree
polynomial $h$ of degree $s$, subject to the condition that
the characteristic of $\phi$ have degree $m$.

\section{Rational torsion in degree \texorpdfstring{$rs$}{rs}}\label{sec:small}

In this section, we prove Theorem~\ref{thm:uniform}. Set $m:=rs$ and $Q:=q^r$
and denote by $E:=\F_Q$ the subfield of $K$ of degree $r$
over $k$. We first relate the rationality of $\phi[h]$ to the
irreducibility of a translate of $h$ over $E$.

Suppose that $k(\theta)=K$ and $\phi[h]\subseteq K$ with
$h(\theta)\ne0$. By Lemma~\ref{lem:division} we have
$X\in K^\times$. Taking constant coefficients in
\eqref{eq:division} gives $b:=h(\theta)=-X^{-1}$. Since
$bY=Yb$ comparison of the coefficients of $\tau^r$ gives
$b^{q^r}=b$. Thus $b\in E^\times$ and
\[
 rs=[k(\theta):k]=[k(\theta):k(b)]\,[k(b):k]\leq sr.
\]
Indeed $\theta$ is a root of $h(T)-b$ and $k(b)\subseteq E$.
Hence $k(b)=E$ and $h(T)-b$ is irreducible over $E$.

Conversely let $b\in E^\times$ generate $E$ over $k$ and
suppose that $h(T)-b$ is irreducible over $E$. Choose a root
$\theta\in K$. Since $b=h(\theta)$ we have
$k(\theta)=E(\theta)=K$. By the surjectivity of the norm
choose $u\in K^\times$ with $\Nm_{K/E}(u)=-b$ and set
$Y:=\theta+u\tau^r$. Write
\[
 h(Y)-b=\sum_{j=i}^s c_j\tau^{rj}
 \quad\text{with }c_i\ne0.
\]
Since $h(\theta)=b$ we have $i\geq1$. Comparing the coefficients
of $\tau^{ri}$ in $Y(h(Y)-b)=(h(Y)-b)Y$ gives
$\theta c_i=c_i\theta^{Q^i}$. Thus $s\mid i$ and hence $i=s$.
Since $h$ is monic we have
\[
 c_s=\prod_{j=0}^{s-1}u^{Q^j}=\Nm_{K/E}(u)=-b.
\]
Thus $h(Y)=b(1-\tau^m)$ and Lemma~\ref{lem:division} gives
$\phi[h]\subseteq K$ for $\phi_T=Y$.

To find such a $b$ we consider the splitting field $L$ of
$h(T)-U$ over $k(U)$
where $U$ is an indeterminate. Set $k_h:=L\cap\ol k$ and $\Gamma:=\Gal(L/k(U))$ and $\Gamma^0:=\Gal(L/k_h(U))$. The polynomial $h(T)-U$ is separable since $h'\ne0$ and
irreducible over $\ol k(U)$ since it is linear in $U$ with
constant leading coefficient. Since $L$ and $\ol k$ are linearly disjoint over $k_h$,
restriction identifies $\Gal(L\ol k/\ol k(U))$ with $\Gamma^0$.
Thus $\Gamma^0$ acts transitively on the $s$ roots. Denote by $\Gamma_r$ the coset of $\Gamma^0$
in $\Gamma$ consisting of the elements acting on $k_h$ by
$c\mapsto c^Q$.

Suppose that $\Gamma_r$ contains an $s$-cycle. We show that
$\mu_r(h)=rs$ for $q$ sufficiently large in terms of $r$ and
$s$. The splitting field over $E(U)$ is $LE$. By the same
linear disjointness we have $LE\cap\ol k=k_hE$. Moreover each element of $\Gamma_r$
extends to $LE$ by fixing $E$ and acts on $k_hE$ by the
$Q$th power map. Let $\mathcal C$ be the conjugacy class
of such an $s$-cycle in $\Gal(LE/E(U))$.

Remove $0$ and the values $h(a)$ with $h'(a)=0$ from $\bA^1_E$
and denote the resulting open set by $V$. Applying the
Chebotarev density theorem \cite[Theorem~3]{Entin} to the
finite \'etale map $h\colon h^{-1}(V)\to V$ gives
\[
 \#\{b\in V(E)\mid\Frob_b=\mathcal C\}
 =\frac{\#\mathcal C}{\#\Gamma^0}Q+O_s(Q^{1/2}).
\]
Here $\Frob_b$ denotes the Frobenius class at $b$. Its cycle
lengths are the degrees of the irreducible factors of $h(T)-b$
over $E$. The error is uniform in $h$ since the graph is given
by $U=h(T)$ and we remove at most $s$ values of $U$. The main
term is at least $Q/s!$ whereas at most
$\sum_{\substack{j\mid r\\j<r}}q^j\leq rQ^{1/2}$ elements of $E$
belong to proper subfields containing $k$. Thus for $q$
sufficiently large some $b$ counted above generates $E$ over
$k$ and gives the required irreducible translate.

If $h$ splits over $k$ then all its roots are simple and lift
to roots of $h(T)-U$ in $k[[U]]$ by Hensel's lemma
\cite[Theorem~2.4.2]{Papikian}. Thus $L\subseteq k((U))$.
Every element of $k((U))$ algebraic over $k$ is fixed by a
power of Frobenius and hence is constant. Consequently $k_h=k$
and $\Gamma_r=\Gamma^0$.

\begin{lemma}\label{lem:affineinertia}
Suppose that $p\nmid s$. The roots of $h(T)-U$ may be indexed
by $\Z/s\Z$ so that $\Gamma^0$ contains $i\mapsto i+1$ and
$\Gamma_r$ contains $i\mapsto Qi+c$ for every $c\in\Z/s\Z$.
\end{lemma}

\begin{proof}
Set $U=w^{-s}$ and let $\zeta$ be a primitive $s$th root
of unity. The reduction of $w^sh(Z/w)-1$ modulo $w$ is
$Z^s-1$. By Hensel's lemma each $\zeta^i$ lifts uniquely
to a root $Z_i\in\ol k[[w]]$. The roots of $h(T)-U$ are
therefore
\[
 T_i:=Z_i/w=\zeta^iw^{-1}+O(1).
\]
The automorphism of $\ol k((w))$ fixing $\ol k$ and taking
$w$ to $\zeta^{-1}w$ fixes $U$ and takes $T_i$ to $T_{i+1}$
by uniqueness of the lifts. Likewise the automorphism fixing
$w$ and raising the coefficients to the $Q$th power takes
$T_i$ to $T_{Qi}$. Restricting to $L$ and composing gives
the assertion, cf.\ \cite[Lemma~5.1 and Corollary~5.3]{AFH}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
\emph{Suppose that $p\nmid s$.}
If $h$ splits over $k$ then $\Gamma_r=\Gamma^0$ contains
an $s$-cycle by Lemma~\ref{lem:affineinertia}. For arbitrary
$h$ the same conclusion holds if $i\mapsto Qi+1$ is an
$s$-cycle on $\Z/s\Z$. By the theorem of Hull and Dobell
\cite[Theorem~1 on p.~233]{HD} this holds under
the congruences in \textup{(ii)(a)}.

For necessity take $h(T)=T^s-1$. If $h(T)-b$ is irreducible
over $E$ and $s>1$ then its roots are $\zeta^i\alpha$ for
a fixed nonzero root $\alpha$ and a primitive $s$th root
of unity $\zeta$. Writing $\alpha^Q=\zeta^c\alpha$ we see
that $i\mapsto Qi+c$ is an $s$-cycle. Its reduction modulo
each divisor of $s$ must therefore be transitive. If $\ell\mid s$
is prime and $Q\not\equiv1\bmod\ell$ then $(1-Q)i\equiv c\bmod\ell$
has a solution, giving a fixed point modulo $\ell$. If $4\mid s$
and $Q\equiv-1\bmod4$ then the square of the permutation is
the identity modulo $4$. Both contradict transitivity. For
$s=1$ the congruences are vacuous.

\smallskip
\noindent\emph{Suppose that $s=p$.}
By transitivity $p\mid\#\Gamma^0$. Since $p^2\nmid p!$ a
Sylow $p$-subgroup $P$ of $\Gamma^0$ is generated by a
$p$-cycle. This suffices when $h$ splits over $k$.

For arbitrary $h$ we claim that $[k_h:k]\mid p-1$.
Since $\Gamma^0$ is normal in $\Gamma$ every conjugate of $P$
in $\Gamma$ is conjugate to $P$ in $\Gamma^0$. Thus
$\Gamma=\Gamma^0N_\Gamma(P)$. Identifying the letters with
$\F_p$ so that $P$ acts by translations, its normalizer in
$S_p$ consists of the maps $x\mapsto ax+b$ with
$a\in\F_p^\times$ and $b\in\F_p$. Indeed a permutation $\pi$
normalizing $P$ satisfies $\pi(x+1)=\pi(x)+a$ for some such
$a$. Since $P\subseteq N_{\Gamma^0}(P)$ we obtain
\[
 [k_h:k]=[\Gamma:\Gamma^0]
 =[N_\Gamma(P):N_{\Gamma^0}(P)]\mid p-1.
\]
If $p-1\mid r$ we therefore have $k_h\subseteq E$ and
$\Gamma_r=\Gamma^0$ contains a $p$-cycle.

Conversely let $p-1\nmid r$ and choose a generator $a$ of
$k^\times$. Set $h(T):=T^p-aT$. This polynomial is squarefree
since $h'=-a$. We have
\[
 a^{(Q-1)/(p-1)}
 =\left(a^{(q-1)/(p-1)}\right)^{1+q+\cdots+q^{r-1}}
 =\left(a^{(q-1)/(p-1)}\right)^r\ne1
\]
since $a^{(q-1)/(p-1)}$ has order $p-1$. Thus $x^{p-1}=a$
has no solution in $E$. The $\F_p$-linear map $h\colon E\to E$
has trivial kernel and is therefore surjective. Every translate
$h(T)-b$ with $b\in E$ has a root in $E$.

\smallskip
\noindent\emph{Suppose that $s=pt$ with $t>1$.}
We give a split squarefree $h$ for which no translate is
irreducible over $E$. The image of $x\mapsto x^p-x$ on $k$
has cardinality $q/p$. For $q\geq s$ choose $t$ distinct
elements $z_i=x_i^p-x_i$ in this image and set
\[
 g(Z):=\prod_{i=1}^t(Z-z_i)
 \quad\text{and}\quad h(T):=g(T^p-T).
\]
The roots of $h$ are the elements of the pairwise disjoint
cosets $x_i+\F_p$.

Suppose that $h(T)-b$ is irreducible over $E$ and let $\alpha$
be a root. Set $z:=\alpha^p-\alpha$. Since $g(z)=b$ we have
\[
 pt=[E(\alpha):E]=[E(\alpha):E(z)]\,[E(z):E]\leq pt.
\]
Thus $g(Z)-b$ is the minimal polynomial of $z$ over $E$ and
$E(z)=\F_{Q^t}$. Since $t>1$ the coefficient of $Z^{t-1}$
is unchanged on subtracting $b$. Taking traces gives
\[
 \operatorname{Tr}_{E(z)/E}(z)=\sum_{i=1}^t z_i.
\]
Each $z_i=x_i^p-x_i$ has trace zero from $E$ to $\F_p$.
By transitivity of the trace we have
\[
 0=\operatorname{Tr}_{E(z)/\F_p}(z)
 =\sum_{j=0}^{N-1}(\alpha^p-\alpha)^{p^j}
 =\alpha^{Q^t}-\alpha
\]
where $p^N=Q^t$. This gives $\alpha\in E(z)$ contrary to
$[E(\alpha):E(z)]=p$.
\end{proof}

\section{Rational torsion in degree \texorpdfstring{$rs+2$}{rs+2}}\label{sec:curve}

As before let $h\in k[T]$ be monic and squarefree of degree
$s\geq1$ and let $r\geq3$. Set $m:=rs+2$ and $K:=\F_{q^m}$.
In this section we construct $q^{2r+1}+O(q^{2r+1/2})$
distinct classes in $\mathcal M(h)$. Let $\phi$ be a
Drinfeld module of rank $r$ over $K$ and set $Y:=\phi_T$
and $\theta:=\partial(Y)$. Suppose that $h(\theta)\ne0$.
By Lemma~\ref{lem:division} we have
\[
 \phi[h]\subseteq K
 \ \Longleftrightarrow\
 1+Xh(Y)=\tau^m\quad\text{for some }X\in\Ore.
\]
Moreover $X$ is uniquely determined by $Y$ and commutes with
every element of $\End_K(\phi)$. In particular
\[
 XY=YX\quad\text{and}\quad \qdeg X=m-rs=2.
\]

Since $\qdeg X=2$ we consider double covers of $\bP^1$.
More precisely we seek a smooth projective curve $C$ over
$k$ with functions $x$ and $y$ of degrees $2$ and $r$
respectively such that the zero divisor of $F:=1+xh(y)$
is a closed point of degree $m$. We associate to $C$ a
Drinfeld module $\rho$ of rank one such that $\rho_F=\tau^m$. Taking $X:=\rho_x$ and $Y:=\rho_y$
gives the desired relation. We count the resulting classes
in Proposition~\ref{prop:scalarcount}. In Section~\ref{sec:inverse}
we show that all but $O(q^{2r})$ of the classes in $\mathcal M(h)$
arise in this manner.

Let $C$ be a smooth projective geometrically integral curve
of genus $g_C$ over $k$. Denote by $\sigma$ the $q$-power
Frobenius on $C(\ol k)$ and by the same letter the automorphism
of $\ol k(C)$ fixing $k(C)$ and taking $c\in\ol k$ to $c^q$.
Fix $O_0\in C(\F_{q^2})$ and set $O_i:=\sigma^iO_0$ for
$i\in\Z$. Thus $O_{i+2}=O_i$. Denote by $O$ the closed point
of $C$ corresponding to the orbit of $O_0$.

Set $B:=k[C\setminus\{O\}]$. For $0\ne b\in B$ set
$\deg_O b:=\deg((b)_\infty)$. A \emph{Drinfeld $B$-module
of rank one} over $K$ is a $k$-algebra homomorphism
$\rho\colon B\to\Ore$ such that $\qdeg\rho_b=\deg_O b$
for all $0\ne b\in B$. As before $\rho$ and $\rho'$ are
isomorphic over $K$ if $\rho'_b=c^{-1}\rho_bc$ for some
$c\in K^\times$ and all $b\in B$. We recall the construction
of such modules from divisor classes, cf.\
\cite[\S\S 0.3.4--0.3.5]{Thakur} and
\cite[(21) and Proposition~3.1]{GP}.

\begin{proposition}\label{prop:shtuka}
Suppose that the zero divisor of $F\in B$ is a closed point
of degree $m$. Fix a geometric zero $P$ of $F$. For each
choice of $P$ and $O_0$ the construction below gives
$\#\Jac(C)(k)$ distinct $K$-isomorphism classes of Drinfeld
$B$-modules of rank one satisfying
\[
 \rho_F=\tau^m\quad\text{and}\quad
 \partial(\rho_b)=b(P)\quad\text{for all }b\in B.
\]
\end{proposition}

\begin{proof}
Since $(F)_\infty=(m/\deg O)O$ we have $\deg O\mid m$.
Thus $O_0\in C(K)$ and over $\ol k$ we have
\begin{equation}\label{eq:divF}
 \div(F)=\sum_{i=0}^{m-1}(\sigma^iP-O_i).
\end{equation}
We first count the divisor classes $[D]$ of degree $g_C$ on
$C_{\ol k}$ for which
\begin{equation}\label{eq:Dcondition}
 D-\sigma D\sim P-O_0.
\end{equation}
Writing $[D]=[g_CO_0]+H$ with $H\in\Jac(C)(\ol k)$ we obtain
\[
 (1-\sigma)H=[P-(g_C+1)O_0+g_CO_1].
\]
By Lang's theorem \cite[Corollary to Theorem~1 on p.~557]{Lang}
the map $1-\sigma$ is surjective with kernel $\Jac(C)(k)$.
Hence there are precisely $\#\Jac(C)(k)$ such classes. Each
is fixed by $\sigma^m$ since by \eqref{eq:divF} we have
\[
 D-\sigma^mD\sim\sum_{i=0}^{m-1}(\sigma^iP-O_i)=\div(F).
\]

We show that each class contains a unique effective divisor,
cf.\ \cite[Lemma~0.3.1 and Corollary~0.3.3]{Thakur}. For a
divisor $E$ on $C_{\ol k}$ set
\[
 L(E):=\{v\in\ol k(C)^\times\mid\div(v)+E\geq0\}\cup\{0\}
 \quad\text{and}\quad \ell(E):=\dim_{\ol k}L(E).
\]
Fix a representative $D$ and define $E_j$ for $j\in\Z$ by
$E_0:=D$ and $E_{j+1}:=E_j+O_j$. By \eqref{eq:Dcondition}
we have
\[
 E_j-\sigma E_{j-1}=D-\sigma D+O_0\sim P.
\]
In particular $\ell(E_j-P)=\ell(E_{j-1})$.

Let $j_0$ be the least integer for which $\ell(E_{j_0})>0$.
Such an integer exists since $\deg E_j=g_C+j$. Choose
$0\ne v\in L(E_{j_0})$. Since $\ell(E_{j_0}-P)=0$ the
effective divisor $\div(v)+E_{j_0}$ does not contain $P$.
The same holds for $\div(v)+E_j$ for all $j\geq j_0$ since
$O_i\ne P$ for every $i$. Thus for $j\geq j_0$ we have
\[
 \ell(E_j)-\ell(E_{j-1})=\ell(E_j)-\ell(E_j-P)=1.
\]
It follows that $\ell(E_j)=j-j_0+1$ for $j\geq j_0$. On the
other hand $\ell(E_j)=j+1$ for $j>g_C-2$ by Riemann--Roch.
Hence $j_0=0$ and
\[
 \ell(D)=1\quad\text{and}\quad
 \ell(D-P)=\ell(D-O_1)=0
\]
since $E_{-1}=D-O_1$. Take $D$ to be the unique effective
representative of its class. Then $\sigma^mD=D$ by uniqueness
and neither $P$ nor $O_1$ belongs to the support of $D$.

By \eqref{eq:Dcondition} we may choose $w\in\ol k(C)^\times$
such that
\begin{equation}\label{eq:shtukadivisor}
 \div(w)=\sigma D-D+P-O_0.
\end{equation}
Set $\omega_0:=1$ and $\omega_i:=\prod_{j=0}^{i-1}\sigma^jw$
for $i\geq1$. Summing the conjugates of \eqref{eq:shtukadivisor}
gives
\begin{equation}\label{eq:omegadiv}
 \div(\omega_i)+E_i=\sigma^iD+\sum_{j=0}^{i-1}\sigma^jP.
\end{equation}
In particular $\div(\omega_m)=\div(F)$. Replacing $w$ by
$cw$ with $c\in\ol k^\times$ multiplies $\omega_m$ by
$c^{(q^m-1)/(q-1)}$. Since $F/\omega_m\in\ol k^\times$ we
may therefore assume that $\omega_m=F$. It follows that
\[
 \frac{\sigma^mw}{w}=\frac{\sigma\omega_m}{\omega_m}
 =\frac{\sigma F}{F}=1.
\]
Thus $w\in K(C)$ and $\omega_i\in K(C)$ for all $i\geq0$.

Since $D$ avoids $O_1$ and $P$ is a zero of $F$ the divisor
on the right hand side of \eqref{eq:omegadiv} does not
contain $O_{i-1}=\sigma^iO_1$ for $i\geq1$. Hence $\omega_i\in L(E_i)\setminus L(E_{i-1})$. Since
$\ell(E_i)=i+1$ for $i\geq0$ we obtain
\[
 L_K(E_i):=L(E_i)\cap K(C)=\bigoplus_{j=0}^i K\omega_j.
\]
Set $I_D:=\bigcup_{i\geq0}L_K(E_i)$. We have a $K$-linear
isomorphism $\Psi_D\colon\Ore\xrightarrow{\sim}I_D$ given by\[\sum_{i=0}^j b_i\tau^i\mapsto\sum_{i=0}^j b_i\omega_i.
\]

Let $b\in B$ be nonconstant and set $t:=\deg_O b$. Since
$\deg O\mid t$ we have $(b)_\infty=E_t-D$ and $O_{t-1}=O_1$.
Thus $\div(b)+E_t=(b)_0+D$ does not contain $O_{t-1}$ and
$b\in L_K(E_t)\setminus L_K(E_{t-1})$. In particular $B\subseteq I_D$.

For $b\in B$ set $\rho_b:=\Psi_D^{-1}(b)$. Then
$\qdeg\rho_b=\deg_O b$ for $b\ne0$ and $\rho_F=\tau^m$.
By \eqref{eq:omegadiv} we have $\omega_i(P)=0$ for $i\geq1$
since $P$ does not belong to the support of $E_i$. Hence
$\partial(\rho_b)=b(P)$.

We now verify that $\rho$ respects multiplication.
Since $\omega_{i+j}=\omega_j\sigma^j\omega_i$ we have
\[
 \Psi_D(\tau^jU)=\omega_j\sigma^j(\Psi_D(U))
\]
for $U\in\Ore$ and $j\geq0$. Taking $U=\rho_b$ gives
$\Psi_D(\tau^j\rho_b)=\omega_jb$ since $\sigma b=b$. By
$K$-linearity we obtain
\begin{equation}\label{eq:rightaction}
 \Psi_D(U\rho_b)=b\Psi_D(U)\quad\text{for all }U\in\Ore.
\end{equation}
Taking $U=\rho_a$ gives $\rho_a\rho_b=\rho_{ab}$. Thus $\rho$
is an injective homomorphism of $k$-algebras.

For fixed $D$ let $w'$ be another choice of $w$ satisfying
\eqref{eq:shtukadivisor} and $\omega'_m=F$. Then
$w'/w\in K^\times$ and $\Nm_{K/k}(w'/w)=1$. Hence
$w'=c^{1-q}w$ for some $c\in K^\times$. It follows that
$\omega'_i=c^{1-q^i}\omega_i$ and $\rho'_b=c^{-1}\rho_bc$
for all $b\in B$.

We show that distinct divisors give rise to nonisomorphic
modules. Set $B_K:=K\otimes_k B$. For each closed point
$Q$ of $C_K$ away from $O$ denote by $\mathfrak p_Q$ the
corresponding maximal ideal of $B_K$ and by $n_Q$ its
multiplicity in $D$. Since the multiplicities in $E_i$ at
the points above $O$ tend to infinity with $i$ we have
\[
 I_D=\prod_{Q\nmid O}\mathfrak p_Q^{-n_Q}.
\]
In particular $I_D$ is an invertible fractional ideal of the
Dedekind domain $B_K$. Suppose that $D$ and $D'$ give rise
to isomorphic modules with $\rho'_b=c^{-1}\rho_bc$ for all
$b\in B$. By \eqref{eq:rightaction} the map
\[
 I_D\longrightarrow I_{D'}\quad\text{given by}\quad
 \Psi_D(U)\longmapsto\Psi_{D'}(c^{-1}Uc)
\]
is a $B_K$-linear isomorphism fixing $1$. Extending scalars
to $K(C)$ gives the identity. Hence $I_D=I_{D'}$ and the
divisors agree away from $O$. Both have degree $g_C$ and
avoid $O_1$. Thus $D=D'$.
\end{proof}

The condition that $(F)_0$ be a closed point of degree $m$
will amount to the irreducibility of a polynomial of degree
$m$ over $k$. We prove a counting lemma which we shall also
use in Section~\ref{sec:free}.

\begin{lemma}\label{lem:linearseries}
Let $v\geq2$ and $M>vs$ be integers and set $X_0:=-1/h(T)$.
Let $V\subseteq k[T]_{\leq M}$ be a $k$-vector space such that
\[
 kh^v+kTh^v+kh^vX_0+kh^vX_0^2\subseteq V.
\]
Suppose that every element of $V$ is constant modulo $h$ and
that $V$ contains a monic polynomial of degree $M$ relatively
prime to $h$. Set $n:=\dim_k V-1$. Then
\[
 \#\{G\in V\mid G\text{ is monic and irreducible of degree }M\}
 =\frac{q^n}{M}+O_M(q^{n-1/2}).
\]
\end{lemma}

\begin{proof}
Choose a monic $R\in V$ of degree $M$ relatively prime to $h$.
Homogenizing a basis of $V$ to degree $M$ gives a morphism
$\iota\colon\bP^1\to\bP^n$ since the homogenizations of $R$
and $h^v$ have no common zero. Denote its image by $\mathcal Y$.
On the open set $h(T)\ne0$ of the affine line the inverse
is given by the ratio $Th^v/h^v=T$. Thus $\iota$ is birational
onto $\mathcal Y$ and $\mathcal Y$ is a geometrically integral
curve of degree $M$.

Since every element of $V$ is constant modulo $h$ the roots
of $h$ have the same image in $\bP^n(k)$. Also $\iota(\infty)$
is $k$-rational. Hence a hyperplane meeting $\mathcal Y$ in a
single Frobenius orbit of length $M$ avoids these points. Its
pullback to $\bP^1$ gives a monic irreducible polynomial of
degree $M$ in $V$ upon dividing by the leading coefficient.
Conversely the roots of any such polynomial are distinct and
lie in the open set on which $\iota$ is an isomorphism onto
its image. This gives a bijection between the polynomials in
question and the hyperplanes over $k$ with this property.

In order to apply \cite[Theorem~1]{Entin} we show that
$\mathcal Y$ is quasireflexive. It suffices to find a
hyperplane over $\ol k$ meeting $\mathcal Y$ in $M-1$ distinct
smooth points with intersection multiplicity two at one of
them and one at all the others,
cf.\ \cite[\S 2]{Entin}. Choose $t\in\ol k$ with
$h(t)h'(t)\ne0$ and set $Z:=X_0-X_0(t)$. Then
\[
 Z(t)=0\quad\text{and}\quad Z'(t)=\frac{h'(t)}{h(t)^2}\ne0.
\]
For $a\in\ol k$ set $R_a:=R/h^v+aT$ and
\[
 \psi_a:=\frac{R_a-R_a(t)-(R_a'(t)/Z'(t))Z}{Z^2}.
\]
The numerator vanishes to order at least two at $t$ and
hence $\psi_a$ is regular at $t$. The coefficient of $a$
in $\psi_a$ is
\[
 \frac{T-t-Z/Z'(t)}{Z^2}.
\]
Since $Z(\infty)=1/h(t)$ this function has a simple pole
at infinity. Its derivative is therefore nonzero in every
characteristic. Thus at most one value of $a$ gives
$\psi_a'=0$. We may choose $a$ such that $\psi_a'\ne0$ and
\[
 \deg(R+aTh^v)=M\quad\text{and}\quad
 R_a(u)\ne R_a(t)\quad\text{if }Z(u)=0\text{ and }u\ne t.
\]
Indeed each of the remaining conditions excludes at most
one value of $a$.

For $c\in\ol k$ consider the polynomial
\[
 \begin{aligned}
 S_c&:=h^vZ^2(\psi_a-c)\\
 &=R+aTh^v-R_a(t)h^v-\frac{R_a'(t)}{Z'(t)}h^vZ-ch^vZ^2.
 \end{aligned}
\]
We have $S_c\in V\otimes_k\ol k$ and $\deg S_c=M$ since
$\deg(h^vZ)\leq vs$ and $\deg(h^vZ^2)\leq vs$. Since $h^vZ$ is divisible by $h$ and
$h^vZ^2=h^{v-2}(1-h/h(t))^2$ we have
$S_c\equiv R-c\pmod h$ if $v=2$ and
$S_c\equiv R\pmod h$ if $v>2$. Thus at most one value of $c$ gives a common zero of $S_c$
and $h$. For $c\ne\psi_a(t)$ the zero at $t$ has multiplicity
two. By our choice of $a$ no other zero of $Z$ is a zero of
$S_c$. Any further multiple zero $u$ away from the roots of
$h$ would satisfy $\psi_a(u)=c$ and $\psi_a'(u)=0$. Since
$\psi_a'\ne0$ this excludes only finitely many values of $c$.
Avoiding these values and the preceding exceptions gives the
required hyperplane.

There are $(M-1)!$ cycles of length $M$ in the symmetric
group $S_M$. By \cite[Theorem~1]{Entin} the number of
hyperplanes in question is therefore
\[
 \frac{(M-1)!}{M!}q^n+O_M(q^{n-1/2})
 =\frac{q^n}{M}+O_M(q^{n-1/2})
\]
since $n\leq M$.
\end{proof}

Set $g:=\lfloor(r-1)/2\rfloor$ and $d:=g+1$. Thus $r=2d-1$
or $r=2d$. Consider the affine curve over $k$ given by
\begin{equation}\label{eq:model}
 y^2+\lambda(x)y=f(x)
\end{equation}
where
\[
 \lambda(T)=\sum_{i=0}^d\lambda_iT^i
 \quad\text{and}\quad
 f(T)=\sum_{i=0}^{2d}f_iT^i.
\]
We require that $\deg f=r$ and
\[
 U^2+\lambda_dU-f_{2d}=(U-\beta)(U-\beta^q).
\]
For odd $r$ set $\beta:=0$ and for even $r$ choose
$\beta\in\F_{q^2}\setminus k$. Thus
$\lambda_d=-(\beta+\beta^q)$ and $f_{2d}=-\beta^{q+1}$.
For fixed $\beta$ the remaining $N:=3d=3g+3$ coefficients
are arbitrary subject to $f_r\ne0$ when $r$ is odd.
As before set $F:=1+xh(y)$.

\begin{lemma}\label{lem:count}
Suppose that \eqref{eq:model} is smooth. Its smooth projective
completion $C$ is geometrically integral of genus $g$.
Denote by $O_1$ and $O_0$ the points above infinity at which
$y/x^d$ takes the values $\beta$ and $\beta^q$ respectively.
These points coincide if $r$ is odd. We have
\[
 (x)_\infty=O_0+O_1\quad\text{and}\quad
 (y)_\infty=\frac r2(O_0+O_1).
\]
For each $\beta$ the number of smooth models for which
$(F)_0$ is a closed point of degree $m$ is
\[
 \frac{q^N}{m}+O(q^{N-1/2}).
\]
\end{lemma}

\begin{proof}
Set $u:=1/x$ and $v:=u^dy$. The equation at infinity is
\begin{equation}\label{eq:infinitychart}
 v^2+u^d\lambda(1/u)v=u^{2d}f(1/u).
\end{equation}
At $u=0$ we have $(v-\beta)(v-\beta^q)=0$. Suppose first
that $r=2d-1$. Since $\lambda_d=f_{2d}=0$ we may write
\[
 v^2=u\big(f_r+uA_0(u)-vB_0(u)\big)
\]
for some polynomials $A_0$ and $B_0$. The expression in
parentheses is a unit at the unique point $O_0=O_1$ above
infinity since $f_r\ne0$. Thus $O_0$ is smooth with local
parameter $v$ and
\[
 \ord_{O_0}(u)=2\quad\text{and}\quad
 \ord_{O_0}(y)=1-2d=-r.
\]
If $r=2d$ then $\beta$ and $\beta^q$ are distinct and nonzero.
Hence both points above infinity are smooth with local
parameter $u$ and $y=v/u^d$ has a pole of order $d$ at each.
This proves the assertions on the poles of $x$ and $y$.
In particular
\[
 (F)_\infty=(x)_\infty+s(y)_\infty=\frac m2(O_0+O_1).
\]

The two charts give a finite flat map $\pi\colon C\to\bP^1$
of degree two. The first coordinate ring is free over $k[x]$
with basis $1$ and $y$ and the second is free over $k[u]$
with basis $1$ and $v$. Since $v=x^{-d}y$ we have
\[
 \pi_*\cO_C\simeq\cO_{\bP^1}\oplus\cO_{\bP^1}(-d).
\]
Thus $h^0(\cO_{C_{\ol k}})=1$ and
$h^1(\cO_{C_{\ol k}})=d-1=g$ by
\cite[Tags~01XC and~01XT]{Stacks}. In particular $C_{\ol k}$
is connected and hence integral since it is smooth,
cf.\ \cite[Tag~0357]{Stacks}.

We next bound the number of singular models. At a singular
point with $x=a$ and $y=b$ in $\ol k$ we have
\[
 \begin{aligned}
 \lambda(a)&=-2b\\
 f'(a)&=b\lambda'(a)\\
 f(a)&=b^2+b\lambda(a).
 \end{aligned}
\]
These equations determine $\lambda_0$ and then $f_1$ and
$f_0$ in every characteristic. Thus the $N$ coefficients
are polynomials of degree at most $D_0$ in $a$ and $b$ and
the remaining $N-3$ coefficients, where $D_0$ depends only
on $r$. For $j$ sufficiently large in terms of $r$ we have
\[
 \binom{j+N}{N}>\binom{D_0j+N-1}{N-1}.
\]
Hence the monomials of degree at most $j$ in the $N$
coefficients become linearly dependent upon substitution.
It follows that all singular models lie on a hypersurface
of bounded degree in $\bA^N$. By \cite[Corollary~2.2]{LR}
there are $O(q^{N-1})$ such models over $k$.

It remains to impose the condition on $(F)_0$. Set
$X_0:=-1/h(T)$ and
\begin{equation}\label{eq:elimination}
 G(T):=h(T)^r\big(T^2+\lambda(X_0)T-f(X_0)\big).
\end{equation}
Since $h^rX_0^i=(-1)^ih^{r-i}$ for $0\leq i\leq r$ and
$\deg\lambda<r$ we have
\[
 \deg G=rs+2=m\quad\text{and}\quad
 G\equiv(-1)^{r+1}f_r\pmod h.
\]
In particular $G$ is monic and $h$ is a unit modulo $G$.
In the affine coordinate ring $B=k[x]\oplus k[x]y$ we have
$xh(y)\equiv-1\bmod F$. Thus the substitutions
$x\mapsto-1/h(T)$ and $y\mapsto T$ give an isomorphism
\[
 B/(F)\xrightarrow{\sim} k[T]/(G)
\]
with inverse given by $T\mapsto y$. Hence $(F)_0$ is a
closed point of degree $m$ if and only if $G$ is irreducible.

For fixed $\beta$ set
\[
 \begin{aligned}
 G_*&:=h^r(T-\beta X_0^d)(T-\beta^q X_0^d)\\
 V_0&:=h^r\big(k[X_0]_{\leq 2g+1}+Tk[X_0]_{\leq g}\big)\\
 V&:=kG_*\oplus V_0.
 \end{aligned}
\]
Here the subscripts bound the degrees in $X_0$. Allowing
$f_r=0$ for the moment when $r$ is odd we have
\[
 G-G_*=h^r\left(T\sum_{j=0}^g\lambda_jX_0^j
                     -\sum_{i=0}^{2g+1}f_iX_0^i\right).
\]
Thus the map from $k^N$ to $V_0$ taking the coefficients to
$G-G_*$ is linear and surjective. Since $G_*$ is monic of
degree $m$ and every element of $V_0$ has degree less than
$m$ the monic polynomials of degree $m$ in $V$ form the
coset $G_*+V_0$. Set $n':=\dim_k V_0$. The kernel of the
above map has dimension $N-n'$ and hence each polynomial in
this coset occurs $q^{N-n'}$ times.

Since $g\geq1$ we have
\[
 kh^r+kTh^r+kh^rX_0+kh^rX_0^2\subseteq V_0.
\]
Every $G\in G_*+V_0$ satisfies $G\equiv(-1)^{r+1}f_r\bmod h$.
Since $G_*+V_0$ spans $V$ it follows that every element of
$V$ is constant modulo $h$. Any choice with $f_r\ne0$ gives
a monic $G$ relatively prime to $h$. Applying
Lemma~\ref{lem:linearseries} with $v=r$ and $M=m$ we obtain
\[
 q^{N-n'}\left(\frac{q^{n'}}m+O(q^{n'-1/2})\right)
 =\frac{q^N}m+O(q^{N-1/2})
\]
choices for which $G$ is irreducible. For each such choice
we have $f_r\ne0$ since otherwise $h\mid G$. Excluding the
$O(q^{N-1})$ singular models proves the lemma.
\end{proof}

By a \emph{labelled model} we mean a smooth model counted in
Lemma~\ref{lem:count} together with the choice of $\beta$.
When $r$ is even the two choices $\beta$ and $\beta^q$ give
the same equation. The label specifies which of the two
points above infinity is $O_1$.

Fix a labelled model and a geometric zero $P$ of $F$. Let
$\rho$ be one of the modules constructed in
Proposition~\ref{prop:shtuka}. Set $X:=\rho_x$ and $Y:=\rho_y$.
Restricting $\rho$ along the map $A\to B$ taking $T$ to $y$
gives a Drinfeld $A$-module $\phi$ with $\phi_T=Y$. By
Lemma~\ref{lem:count} we have
\[
 \qdeg X=\deg_O x=2\quad\text{and}\quad
 \qdeg Y=\deg_O y=r.
\]
Moreover
\[
 1+Xh(Y)=\rho_F=\tau^m\quad\text{and}\quad
 \theta=\partial(Y)=y(P).
\]
Since $1+x(P)h(\theta)=0$ we have $h(\theta)\ne0$ and
$G(\theta)=0$ by \eqref{eq:elimination}. Since $G$ is irreducible
of degree $m$ we have $k(\theta)=K$. Lemma~\ref{lem:division}
gives $\phi[h]\subseteq K$. Thus $[\phi]\in\mathcal M(h)$.

\begin{proposition}\label{prop:centralizer}
For every labelled model we have
\[
 \End_K(\phi)=\cent(Y)=\rho(B)=k[X]\oplus k[X]Y.
\]
In particular $\End_K(\phi)\cap K=k$ and $\End_K(\phi)$
contains no element of degree one in $\tau$.
\end{proposition}

\begin{proof}
Since $\rho$ is injective and $B=k[x]\oplus k[x]y$ we have
\[
 k[X]\oplus k[X]Y=\rho(B)\subseteq\cent(Y).
\]
Conversely let $U\in\cent(Y)$. By Lemma~\ref{lem:division}
we have $UX=XU$. Hence $U$ commutes with every element of
$\rho(B)$. Since $U$ commutes with $\rho_b$ for every $b\in B$, it
follows from \eqref{eq:rightaction} that right multiplication
by $U$ on $\Ore$ corresponds under $\Psi_D$ to a $B_K$-linear
endomorphism of $I_D$. Since $I_D$ is a fractional ideal of
$B_K$, extending scalars to the field of fractions $K(C)$
gives a linear endomorphism of the one-dimensional vector
space $K(C)$ over itself. Hence the endomorphism of $I_D$
is given by multiplication by some $a\in K(C)$. We have
$aI_D\subseteq I_D$ and multiplying both sides by the inverse
ideal $I_D^{-1}$ gives $aB_K\subseteq B_K$. Thus $a\in B_K$.

Left multiplication by $\tau$ commutes with right multiplication
by $U$. Under $\Psi_D$ the former is given by $v\mapsto w\sigma v$.
Applying the two maps to $1$ in either order gives
$w\sigma a=aw$. Thus $a\in B_K^\sigma=B$ and
$\Psi_D(U)=a=\Psi_D(\rho_a)$. Hence $U=\rho_a$.

The only functions on $C$ without poles are the constants in
$k$. A function of degree one would give a finite birational
map $C\to\bP^1$ and hence an isomorphism by
\cite[Tag~0AB1]{Stacks}. Since $g\geq1$ this is impossible.
The last assertion now follows from $\qdeg\rho_b=\deg_O b$
for $0\ne b\in B$.
\end{proof}

\begin{proposition}\label{prop:scalarcount}
For fixed $h$ the labelled models of Lemma~\ref{lem:count}
give $q^{2r+1}+O(q^{2r+1/2})$ distinct classes in
$\mathcal M(h)$. Each labelled model contributes precisely
$m\#\Jac(C)(k)$ classes.
\end{proposition}

\begin{proof}
We first show that the $K$-isomorphism class of $\phi$
determines the labelled model and the point $P$. By
Lemma~\ref{lem:division} the operator $Y$ determines $X$.
Since $\qdeg X^j=2j$ the map $k[x]\to k[X]$ taking $x$ to
$X$ is an isomorphism. By Proposition~\ref{prop:centralizer}
the expression
\[
 Y^2=f(X)-\lambda(X)Y
\]
in $k[X]\oplus k[X]Y$ is unique. Thus $Y$ determines $f$
and $\lambda$. The point $P$ is determined by
$x(P)=\partial(X)$ and $y(P)=\partial(Y)$.

For odd $r$ we have $\beta=0$. For $r=2d$ we claim that
\begin{equation}\label{eq:recoverbeta}
 \beta=\frac{\lc(Y)}{\lc(X^d)}.
\end{equation}
Indeed $E_r=D+d(O_0+O_1)$ and $E_{r-1}=E_r-O_1$. Since
$y/x^d$ takes the value $\beta$ at $O_1$ we have
\[
 \ord_{O_1}(y-\beta x^d)\geq1-d\quad\text{and}\quad
 \ord_{O_0}(y-\beta x^d)\geq-d.
\]
Thus
\[
 \Psi_D(Y-\beta X^d)=y-\beta x^d
 \in L_K(E_{r-1})=\bigoplus_{j=0}^{r-1}K\omega_j.
\]
Hence the coefficient of $\tau^r$ in $Y-\beta X^d$ vanishes.
This proves \eqref{eq:recoverbeta}.

Replacing $Y$ by $c^{-1}Yc$ with $c\in K^\times$ replaces
$X$ by $c^{-1}Xc$ since $c$ commutes with $\tau^m$. This
preserves the equation of the curve and the coordinates of
$P$. Both leading coefficients in \eqref{eq:recoverbeta}
are multiplied by $c^{q^r-1}$ and hence the label is also
unchanged.

For a fixed labelled model and a fixed $P$ the operators
$X$ and $Y$ determine $\rho$ since $x$ and $y$ generate $B$.
Thus distinct $K$-isomorphism classes of $\rho$ give distinct
classes of $\phi$. There are $m$ choices of $P$ and for each
$P$ we obtain $\#\Jac(C)(k)$ classes by
Proposition~\ref{prop:shtuka}.

By \cite[Corollaries~2.2 and~2.14]{AHL} we have
$\#\Jac(C)(k)=q^g+O_g(q^{g-1/2})$ uniformly in $C$.
Since $N=3g+3$ it follows from Lemma~\ref{lem:count} that
for fixed $\beta$ the number of classes is
\[
 \left(\frac{q^N}{m}+O(q^{N-1/2})\right)
 \left(mq^g+O(q^{g-1/2})\right)
 =q^{4g+3}+O(q^{4g+5/2}).
\]
For $r=2g+1$ there is one label and $4g+3=2r+1$.
For $r=2g+2$ there are $q^2-q$ labels and $4g+5=2r+1$.
In either case we obtain $q^{2r+1}+O(q^{2r+1/2})$ classes.
\end{proof}

\section{Recovering the double cover and the degree of the characteristic}
\label{sec:inverse}\label{sec:free}

In this section we prove Theorem~\ref{thm:count}. As before
set $m:=rs+2$ and $K:=\F_{q^m}$. Let $[\phi]\in\mathcal M^*(h)$
and set $Y:=\phi_T$ and $\theta:=\partial(Y)$. By
Lemma~\ref{lem:division} there is a unique $X\in\Ore$ such that
$1+Xh(Y)=\tau^m$. Moreover $XY=YX$ and $\qdeg X=2$.
Set $\alpha:=\partial(X)$. Since $\alpha h(\theta)=-1$
we have $k(\alpha)\subseteq k(\theta)$.

We ask how many of these classes arise from the construction of
Section~\ref{sec:curve}? If $Y\notin k[X]$ we recover the
equation of the double cover from the action of $Y$ on $\Ore$.
To bound the contribution of singular curves we count line
bundles on their partial normalizations. If $Y=a(X)$ for
some $a\in k[T]$ then $\theta=a(\alpha)$ and $\alpha$ is a
root of $1+Th(a(T))$. In this case we obtain an exact count
in terms of supersingular Drinfeld modules of rank two.

\begin{proposition}\label{prop:inverse}
The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $Y\in k[X]$ then $r$ is even and $[k(\theta):k]\leq m/2$.
\item Of the classes in $\mathcal M^*(h)$ with $Y\notin k[X]$
all but $O(q^{2r})$ arise from the labelled models of
Proposition~\ref{prop:scalarcount}.
\end{enumerate}
\end{proposition}

Write $X=\alpha+x_1\tau+x_2\tau^2$ with $x_2\ne0$.
Set $I:=\Ore$ and let $K$ act on $I$ on the left and $x$
by $x\cdot U:=UX$. Since $\qdeg X^j=2j$ and
$\qdeg(\tau X^j)=2j+1$ we obtain a $K[x]$-basis $e_0:=1$
and $e_1:=\tau$ by successively cancelling leading terms.

Right multiplication by $Y$ is $K[x]$-linear. Denote its
matrix by $H=(H_{ij})$. Let $\sigma$ act on $K$ by $c\mapsto c^q$
and fix $x$. Left multiplication by $\tau$ is given by
$\Phi=J\sigma$ where
\begin{equation}\label{eq:semilinearmatrix}
 J=\begin{pmatrix}
 0&(x-\alpha)/x_2\\
 1&-x_1/x_2
 \end{pmatrix}.
\end{equation}
Indeed $\tau e_0=e_1$ and $x_2\tau e_1=(x-\alpha)e_0-x_1e_1$.

\begin{lemma}\label{lem:inversequadratic}
The characteristic polynomial
\begin{equation}\label{eq:inversecharacteristic}
 R(y):=\det(yI_2-H)=y^2+\lambda(x)y-f(x)
\end{equation}
has coefficients in $k[x]$. It is irreducible over $k(x)$
if and only if $Y\notin k[X]$.
\end{lemma}

\begin{proof}
Since $\Phi H=H\Phi$ we have $HJ=J\sigma(H)$. Thus $H$
and $\sigma(H)$ are conjugate over $K(x)$ and $\sigma(R)=R$.
Applying Cayley--Hamilton to $e_0$ gives
$Y^2+\lambda(X)Y=f(X)$. If $R$ is reducible its roots lie
in $k[x]$ since $k[x]$ is integrally closed. Factoring the
last relation gives $Y\in k[X]$ since $\Ore$ has no zero
divisors. Conversely $Y=a(X)$ gives $H=a(x)I_2$.
\end{proof}

Suppose that $Y\notin k[X]$. Set $g:=\lfloor(r-1)/2\rfloor$
and $d:=g+1$ as in Section~\ref{sec:curve}. For odd $r$ set
$\beta:=0$ and for even $r$ set $\beta:=\lc(Y)/\lc(X^d)$.

\begin{lemma}\label{lem:inverseleading}
We have $\deg\lambda\leq\lfloor r/2\rfloor$ and $\deg f=r$.
Moreover $\beta\in\F_{q^2}$ and
$U^2+\lambda_dU-f_{2d}=(U-\beta)(U-\beta^q)$.
\end{lemma}

\begin{proof}
For $0\ne p=\sum_\nu c_\nu x^\nu\in K[x]$ we have
$p\cdot e_i=\sum_\nu c_\nu e_iX^\nu$ and hence
$\qdeg(p\cdot e_i)=2\deg p+i$. Comparing degrees in
$e_jY=H_{0j}\cdot e_0+H_{1j}\cdot e_1$ gives
\begin{equation}\label{eq:entrydegrees}
 \max_{0\leq i\leq1}\{2\deg H_{ij}+i\}=r+j
\end{equation}
where $\deg0:=-\infty$. The maximum is attained for a
unique $i$ by parity.

If $r=2d-1$ then $\deg H_{10}=d-1$ and $\deg H_{01}=d$
whereas both diagonal entries have degree less than $d$.
If $r=2d$ then $\deg H_{10}<d$ and $\deg H_{01}\leq d$.
Comparing leading terms in $Y$ and $\tau Y$ gives
$[x^d]H_{00}=\beta$ and $[x^d]H_{11}=\beta^q$.
The assertions now follow from $\lambda=-\operatorname{tr}H$
and $f=-\det H$ since $U^2+\lambda_dU-f_{2d}\in k[U]$.
\end{proof}

Adjoining the chart \eqref{eq:infinitychart} with $u=1/x$
and $v=u^dy$ to $R(y)=0$ gives an integral double cover
$\pi\colon S\to\bP^1$. As in Lemma~\ref{lem:count} we have
$\pi_*\cO_S\simeq\cO_{\bP^1}\oplus\cO_{\bP^1}(-d)$.
Thus $H^0(\cO_S)=k$ and $h^1(\cO_S)=g$. Taking constant
coefficients gives a point $P\in S(K)$ with $x(P)=\alpha$
and $y(P)=\theta$. Set $F:=1+xh(y)$.

Let $\widetilde S$ denote the normalization of $S$. By a
\emph{partial normalization} we mean a curve $S'$ with
$\cO_S\subseteq\cO_{S'}\subseteq\cO_{\widetilde S}$ where
we identify the sheaves with their direct images on $S$.
Denote by $\Pic^0(S')$ the group of isomorphism classes of
line bundles of degree zero on $S'$ defined over $k$.

\begin{lemma}\label{lem:partialnormal}
There are at most $2^{g+1}$ partial normalizations of $S$.
For each $S'$ we have $\#\Pic^0(S')\ll_g q^g$ for $q$
sufficiently large in terms of $g$.
\end{lemma}

\begin{proof}
The normalization is finite and commutes with separable
extensions of $k$ by \cite[Tags~0BXR and~0C3N]{Stacks}.
Since $[k(S):k(x)]=2$ we have $h^0(\cO_{\widetilde S})\leq2$.
It follows that
$h^0(\cO_{\widetilde S}/\cO_S)
=\chi(\cO_{\widetilde S})-\chi(\cO_S)\leq g+1$.

Let $A_0$ be a local ring of $\bP^1$ at a closed point
and $\widetilde A$ its integral closure in $k(S)$. Since
$A_0$ is integrally closed the $A_0$-module
$\widetilde A/A_0$ is torsion free of rank one and hence
free. Thus each intermediate order is determined by its
colength in $\widetilde A$. If the order of $S$ has colength
$b$ there are at most $b+1\leq2^b$ choices. The sum of these
colengths weighted by the residue degrees is at most $g+1$.
This proves the first assertion. The same local argument
applies over $K$ even if the generic algebra splits.

Set $b_i:=h^i(\cO_{S'})$ and $n:=g+1$. Since
$\cO_{S'}/\cO_S$ has finite support we have $b_1\leq g$.
Let $\pi'\colon S'\to\bP^1$ be the induced map. For
$[\cL]\in\Pic^0(S')$ set $\cN:=\cL\otimes(\pi')^*\cO(n)$.
Over the field of constants of $S'$ the degree of $\cN$
is $2n/b_0$ and the genus is $b_1/b_0$. Hence $\cN$ is
globally generated by \cite[Tags~0AYZ and~0E3C]{Stacks}
and $h^0(\cN)\geq2n+b_0-b_1$ by Riemann--Roch.

There are at most $n$ singular closed points on $S'$ by
the bound on $h^0(\cO_{\widetilde S}/\cO_S)$. Vanishing at
each imposes at least one linear condition. Thus for $q$
sufficiently large at least half the sections are nonzero
and avoid these points. Each zero divisor occurs
$q^{b_0}-1$ times and determines $[\cL]$. Hence each class
gives $\gg_g q^{2n-b_1}$ effective divisors of degree $2n$
on the smooth locus. There are $O_g(q^{2n})$ such divisors
by summing over partitions of $2n$ and using
$\#S'(\F_{q^i})\leq2(q^i+1)$. Thus
$\#\Pic^0(S')\ll_g q^{b_1}\leq q^g$.
\end{proof}

We now associate a line bundle to $X$ and $Y$. Set
$E:=K(x)[y]/(R)$ and $I_\eta:=I\otimes_{K[x]}K(x)$.
Since $k$ is perfect and $S$ is integral the curve
$S_K$ is reduced, cf.\ \cite[Tag~020I]{Stacks}. Thus $E$
is a field or a product of two fields. The matrix $H$
is not scalar since otherwise $HJ=J\sigma(H)$ would give
$H=a(x)I_2$ with $a\in k[x]$. Choose $e\in I_\eta$ such
that $e$ and $He$ form a basis. The map
$a+by\mapsto ae+bHe$ identifies $E$ with $I_\eta$.

Extend $\sigma$ to $E$ by fixing $y$. Since $\Phi$ commutes
with $x$ and $y$ we have $\Phi(az)=\sigma(a)\Phi(z)$ for
$a$ and $z$ in $E$. Thus $\Phi=b\sigma$ for some $b\in E^\times$
since $\det J\ne0$. Also $\Phi^m$ is multiplication
by $F$ since $\tau^m=1+Xh(Y)$ is central in $\Ore$. Thus
$\prod_{i=0}^{m-1}\sigma^ib=F$.

Set $A_\infty:=K[u]_{(u)}$ and consider the lattices
$L_0:=A_\infty e_0\oplus A_\infty ue_1$ and
$L_1:=A_\infty e_0\oplus A_\infty e_1$.
By \eqref{eq:entrydegrees} the matrix $u^dH$ is regular at
$u=0$ and its lower left entry vanishes there. Thus both
lattices are stable under $v$. Extending $I$ by $L_0$ at
infinity gives a sheaf $\cM$ on $S_K$. Its direct image on
$\bP^1_K$ is $\cO\oplus\cO(-1)$. In particular
\begin{equation}\label{eq:inversecohomology}
 H^0(\cM)=Ke_0\quad\text{and}\quad H^1(\cM)=0.
\end{equation}

\begin{lemma}\label{lem:multiplierorder}
There is a partial normalization $S'$ of $S$ defined over
$k$ such that $\cM$ is a line bundle on $S'_K$.
\end{lemma}

\begin{proof}
Let $\cR$ denote the sheaf of rings given locally by
$\{a\in E\mid a\cM\subseteq\cM\}$.
Since $\cM$ is locally free of rank two over $\bP^1_K$
we have $\cO_{S_K}\subseteq\cR\subseteq\cO_{\widetilde S_K}$.

Let $A_0$ be a local ring of $\bP^1_K$ at a closed point
with uniformizer $t$. Let $H_0$ be the matrix of $y$ or
$v$ on the corresponding lattice. Choose $a\geq0$ maximal
such that $H_0\equiv cI_2\bmod t^a$ for some $c\in A_0$.
Then $U:=t^{-a}(H_0-cI_2)$ is not scalar modulo $t$.
Thus for some $w$ the reductions of $w$ and $Uw$ are
linearly independent. They form a basis over $A_0$ and
the lattice is $A_0[U]w$. Since it spans $E$ we have
$w\in E^\times$. Its ring of multipliers is therefore
$A_0[U]$ and the lattice is free of rank one over this ring.

It remains to show that $\sigma\cR=\cR$. The ring of
multipliers of $\Phi\cM$ is $\sigma\cR$ since $\Phi=b\sigma$.
On the affine chart $\Phi I=\tau\Ore$ and taking constant
coefficients gives $I/\Phi I\simeq K$ with $x$ acting by
$\alpha$ and $y$ by $\theta$. Hence $\cR$ and $\sigma\cR$
agree away from $x=\alpha$ and infinity.

For a closed point $z$ of $\bP^1_K$ let $a_z$ denote the
colength of $\cR$ in the normalization at $z$. Thus
$a_z=a_{\sigma^{-1}z}$ except possibly at $x=\alpha$
since infinity is fixed. On a finite $\sigma$-orbit this
equality cannot fail at just one point. By the local
description in Lemma~\ref{lem:partialnormal} we obtain
$\sigma\cR=\cR$. Galois descent now gives
$\cR=\cO_{S'_K}$ for a partial normalization $S'$ over $k$,
cf.\ \cite[Tag~0CDR]{Stacks}.
\end{proof}

\begin{lemma}\label{lem:inversepoints}
There are smooth $K$-points $P'$ and $Q$ of $S'$ above $P$
and infinity respectively such that $v(Q)=\beta^q$ and
\begin{equation}\label{eq:inverseshtuka}
 b\sigma\cM=\cM(Q-P').
\end{equation}
On the affine chart of $S'_K$ we have
$(F)_0=\sum_{i=0}^{m-1}\sigma^iP'$.
\end{lemma}

\begin{proof}
By \eqref{eq:semilinearmatrix} we have $\Phi L_0=L_1$
since $1-u\alpha$ is a unit at infinity. The quotients
$I/\Phi I$ and $L_1/L_0$ have dimension one over $K$.
They are therefore supported at $K$-points $P'$ above $P$
and $Q$ above infinity. The action of $v$ on the class
of $e_1$ gives $v(Q)=[x^d]H_{11}=\beta^q$.

Both $\cM$ and $b\sigma\cM$ are invertible on $S'_K$.
Trivializing them at either point gives a principal maximal
ideal since the quotient has length one. Thus both points
are smooth. The two inclusions $\Phi I\subset I$ and
$L_0\subset\Phi L_0$ give \eqref{eq:inverseshtuka}.
Iterating on the affine chart gives
$F\cM=\cM(-\sum_{i=0}^{m-1}\sigma^iP')$ as claimed.
\end{proof}

\begin{lemma}\label{lem:inversedesc}
Fix the equation $R(y)=0$ and a partial normalization $S'$.
For fixed $P'$ and $Q$ as above there are at most
$\#\Pic^0(S')$ scalar classes of pairs $X$ and $Y$.
\end{lemma}

\begin{proof}
We may assume that there is at least one class. Choose
one representative of each class and fix one of the
corresponding bundles $\cM_*$ with action $b_*\sigma$.
By \eqref{eq:inverseshtuka} the map $(b/b_*)\sigma$
preserves $\cM\otimes\cM_*^{-1}$.
Its $m$th power is the identity since both products of
conjugates equal $F$. Thus $\cM\otimes\cM_*^{-1}$ descends
to a line bundle $\cL$ on $S'$ by
\cite[Tags~0CDR and~05B2]{Stacks}. By
\eqref{eq:inversecohomology} we have
$\chi(\cM)=\chi(\cM_*)=1$. Hence $\deg\cL=0$ by
\cite[Tags~0B59 and~0AYX]{Stacks}.

An isomorphism of two such bundles over $k$ gives, after
extension to $K$ and tensoring with $\cM_*$, an isomorphism
commuting with the two Frobenius actions. By
\eqref{eq:inversecohomology} it sends $1$ to some
$c\in K^\times$ and hence $\tau^i$ to $\tau^ic$ for all
$i\geq0$. Compatibility with $x$ and $y$ gives $Xc=cX'$
and $Yc=cY'$. Thus the classes inject into $\Pic^0(S')$.
\end{proof}

\begin{lemma}\label{lem:inverseexception}
For $Y\notin k[X]$ let $G$ be as in \eqref{eq:elimination}
and let $P_\theta$ be the minimal polynomial of $\theta$
over $k$. Then
\begin{equation}\label{eq:inversepower}
 G=P_\theta^{m/[k(\theta):k]}.
\end{equation}
Each equation \eqref{eq:inversecharacteristic} contributes
$O(q^g)$ classes. For a fixed labelled model all the classes
arise from Proposition~\ref{prop:scalarcount}.
\end{lemma}

\begin{proof}
Since $G\equiv(-1)^{r+1}f_r\bmod h$ the substitution
$x=-1/h(y)$ identifies the affine geometric zeros of $F$
on $S$ with the roots of $G$. The map $S'\to S$ is
surjective. Thus by Lemma~\ref{lem:inversepoints} these roots
are precisely the conjugates of $\theta$. This proves
\eqref{eq:inversepower} since $G$ is monic of degree $m$.

There are at most $2^{g+1}$ choices of $S'$ and at most
$m$ choices of $P$. There are at most two choices each of
$P'$ and $Q$ since $S'\to\bP^1$ has degree two. The bound
follows from Lemmas~\ref{lem:partialnormal} and~\ref{lem:inversedesc}.

For a labelled model $S'=S=C$ and $P'=P$. Also $Q=O_0$
since $v(Q)=\beta^q$. The map $\Pic^0(C)\to\Jac(C)(k)$ is
injective. Indeed a geometrically trivial line bundle has
a nonzero section over $k$ by base change and is therefore
trivial since its degree is zero, cf.\
\cite[Tags~02KH and~0B40]{Stacks}. Thus there are at most
$m\#\Jac(C)(k)$ classes. By \eqref{eq:recoverbeta} and
Proposition~\ref{prop:scalarcount} our construction gives
precisely this many for the given label.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:inverse}]
If $Y=a(X)$ then $r=2\deg a$ and $k(\theta)=k(\alpha)$
since $\theta=a(\alpha)$ and $\alpha=-1/h(\theta)$.
The polynomial $1+Th(a(T))$ vanishes at $\alpha$ and has
degree $m/2$. This proves \textup{(i)}.

Suppose that $Y\notin k[X]$. Set $N:=3g+3$. Fix a label
$\beta$ as in Section~\ref{sec:curve}. By
Lemma~\ref{lem:inverseexception} any class missed by our
construction gives either a singular model or a polynomial
$G$ with a repeated root. There are $O(q^{N-1})$ singular
models by Lemma~\ref{lem:count}. The same bound holds for
the second set. Indeed the discriminant of $G$ has bounded
degree in the $N$ coefficients by \eqref{eq:elimination}.
It is not identically zero since Lemma~\ref{lem:count}
gives an irreducible $G$ for $q$ sufficiently large.
The bound follows from \cite[Corollary~2.2]{LR}.

Each equation contributes $O(q^g)$ classes. For odd $r$
there is one label and the bound is $O(q^{N-1+g})=O(q^{2r})$.
For even $r$ there are $q^2-q$ labels. We must also count
the equations with $\beta\in k^\times$ for which the two
roots at infinity coincide. There are at most $q^N$ such
equations for each $\beta\in k^\times$. Thus in this case
the bound is $O(q^{N+1+g})=O(q^{2r})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}\textup{(i)}]
If $k(\theta)=K$ then $Y\notin k[X]$ by
Proposition~\ref{prop:inverse}\textup{(i)}. Hence by
Propositions~\ref{prop:scalarcount} and~\ref{prop:inverse}
we have $M(h)=q^{2r+1}+O(q^{2r+1/2})$.
By Proposition~\ref{prop:centralizer} imposing
\eqref{eq:restrictions} removes at most $O(q^{2r})$ classes.
\end{proof}

It remains to count the classes with $Y\in k[X]$. Write
$r=2d$ and $Y=a(X)$ with $\deg a=d\geq2$. Set $D:=ds+1=m/2$
and $B_a(T):=1+Th(a(T))$. Thus $\deg B_a=D$ and
\eqref{eq:division} becomes
\begin{equation}\label{eq:quotientcondition}
 B_a(X)=\tau^{2D}.
\end{equation}

\begin{lemma}\label{prop:quotpoly}
For fixed $a$ there are no solutions of
\eqref{eq:quotientcondition} unless
$B_a=\lc(a)^s\varpi^e$ for some monic irreducible $\varpi$
and $e\geq1$. In this case set $j:=\deg\varpi=D/e$.
Then $[k(\theta):k]=j$ and the number of scalar classes
of $Y=a(X)$ is
\begin{equation}\label{eq:quotpoly}
 j\left\lceil\frac{q^j-1}{q^2-1}\right\rceil.
\end{equation}
\end{lemma}

\begin{proof}
Let $X$ be a solution. Comparing degrees gives $\qdeg X=2$.
Let $\psi$ be the Drinfeld module with $\psi_T=X$ and let
$\varpi$ be the minimal polynomial of $\alpha=\partial(X)$.
Set $j:=\deg\varpi$ and $e:=\ord_\varpi(B_a)$. By the
torsion formula in Section~\ref{sec:prelim} we have
$0=\dim_k\psi[B_a]=2D-jeH(\psi)$. Since $je\leq D$ and
$H(\psi)\leq2$ we obtain $je=D$ and $H(\psi)=2$.
Thus $B_a=\lc(a)^s\varpi^e$ and $\psi$ is supersingular.
Also $[k(\theta):k]=j$ since $k(\theta)=k(\alpha)$.

Conversely fix a root $\alpha$ of $\varpi$. Let $\psi_T=U$
define a supersingular Drinfeld module of rank two over
$\ol k$ with $\partial(U)=\alpha$. Then $\varpi(U)$ is a
monomial by \cite[Theorem~4.4.1]{Papikian}. Hence
$B_a(U)=c\tau^{2D}$ for some $c\in\ol k^\times$. Choose
$w\in\ol k^\times$ with $w^{q^{2D}-1}=c^{-1}$. Then
$X:=w^{-1}Uw$ satisfies \eqref{eq:quotientcondition}.
Since $X$ commutes with $\tau^{2D}$ its coefficients lie in
$K$. Any scalar conjugating two solutions commutes with
$\tau^{2D}$ and hence belongs to $K^\times$.

Thus for each $\alpha$ the number of scalar classes of $X$
is the number of geometric isomorphism classes of such
supersingular modules. By \cite[Corollary~4.4.12]{Papikian}
this is $\lceil(q^j-1)/(q^2-1)\rceil$. Each solution gives
$h(\theta)\ne0$ and $\phi[h]\subseteq K$ by
Lemma~\ref{lem:division}. By uniqueness in that lemma
conjugating $Y$ by $c\in K^\times$ conjugates $X$ by $c$.
Also $a$ is uniquely determined since $\qdeg X^i=2i$.
Summing over the $j$ roots of $\varpi$ gives \eqref{eq:quotpoly}.
\end{proof}

\begin{lemma}\label{lem:irreduciblequotient}
The number of $a\in k[T]$ of degree $d$ for which $B_a$
is irreducible is $q^{d+1}/D+O(q^{d+1/2})$.
\end{lemma}

\begin{proof}
Set $X_0:=-1/h(T)$ and
$V:=h^d\big(k[X_0]_{\leq d}+kT\big)$.
The polynomials $h^dX_0^i$ for $0\leq i\leq d$ have
distinct degrees at most $ds$ and $\deg(Th^d)=D$.
Thus $\dim_k V=d+2$. Each element is constant modulo $h$
and $Th^d+1$ is relatively prime to $h$.

The monic polynomials of degree $D$ in $V$ are precisely
$G_a(T):=h^d(T-a(X_0))$ with $\deg a\leq d$.
If $\deg a<d$ then $h\mid G_a$. Otherwise let $\alpha$ be
a root of $B_a$ and set $\theta:=a(\alpha)$. Then
$\alpha=-1/h(\theta)$ and $G_a(\theta)=0$.
Since $k(\alpha)=k(\theta)$ and both polynomials have
degree $D$ we see that $B_a$ is irreducible if and only if
$G_a$ is irreducible. The assertion follows from
Lemma~\ref{lem:linearseries} with $v=d$ and $M=D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}\textup{(ii)}]
By Propositions~\ref{prop:scalarcount} and~\ref{prop:inverse}
the classes with $Y\notin k[X]$ contribute
$q^{2r+1}+O(q^{2r+1/2})$ to $M^*(h)$. This proves the
result for odd $r$.

Suppose that $r=2d$. By Lemma~\ref{prop:quotpoly} each
irreducible $B_a$ contributes $Dq^{D-2}+O(q^{D-3})$ classes
with $[k(\theta):k]=D$. If $B_a$ is reducible and contributes
to the count then $e\geq2$ and $j=D/e\leq D/2$. Its
contribution is $O(1+q^{j-2})=O(q^{D-3})$ since $D\geq3$.
Summing over the $(q-1)q^d$ choices of $a$ and applying
Lemma~\ref{lem:irreduciblequotient} we obtain
\[
 Dq^{D-2}\left(\frac{q^{d+1}}D+O(q^{d+1/2})\right)
 +O(q^{D+d-2})
 =q^{d(s+1)}+O(q^{d(s+1)-1/2}).
\]
All but $O(q^{d(s+1)-1})$ of these classes have
$[k(\theta):k]=D=m/2$.

For $s\leq3$ we have $d(s+1)\leq2r$ and hence
$M^*(h)=q^{2r+1}+O(q^{2r+1/2})$. For $s\geq4$ we have
$d(s+1)\geq5d\geq2r+2$. Thus the classes with $Y\notin k[X]$
contribute $O(q^{d(s+1)-1})$ and
$M^*(h)=q^{d(s+1)}+O(q^{d(s+1)-1/2})$. The same estimate
holds on requiring $[k(\theta):k]=m/2$.
\end{proof}

\begingroup
\raggedright
\enlargethispage{\baselineskip}
\bibliographystyle{alpha}
\bibliography{torsion_references}
\endgroup

\end{document}